\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype}
\usepackage{xcolor,tikz}
\usepackage[unicode,bookmarksnumbered]{hyperref}
\definecolor{inkblue}{RGB}{31,66,92}
\hypersetup{colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,
  pdftitle={Explicit linear bounds for colouring, list colouring and painting in terms of the Hadwiger number},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Graph minors, list colouring, and online list colouring},
  pdfkeywords={Hadwiger number, paintability, linked graphs, separators}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}

\newcommand{\dens}{\operatorname{dens}}
\newcommand{\chp}{\chi_{\mathrm P}}
\newcommand{\chl}{\chi_{\ell}}
\newcommand{\chf}{\chi_{\mathrm f}}
\newcommand{\Prob}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\title{\bfseries Explicit linear bounds for colouring, list colouring\\
and painting in terms of the Hadwiger number}
\author{Qian Peng\thanks{Corresponding author.
\href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}\and Peiwei Wu}
\date{December 10, 2026}
\begin{document}
\maketitle

\begin{abstract}
Let $h$ be the largest order of a clique minor in a nonempty finite graph. We prove that its chromatic
number is less than $44.210h$, its list chromatic number is less than $48.618h$, and its paint number
is less than $73.952h$. On graphs of bounded order we keep a record of the vertices missed by
successive fractional colourings. If the remaining vertices are too hard to colour, independent
copies of this record supply disjoint pieces of a larger clique minor. To pass to graphs of arbitrary
order we join repeated occurrences of each branch set, charging its terminals to its own surviving
marks. The same construction handles offers made online.
\end{abstract}

\section{Introduction}\label{sec:intro}
Hadwiger asked whether every graph of chromatic number $k$ contains a $K_k$ minor. A recent
preprint constructs graphs whose fractional chromatic number already exceeds their Hadwiger
number~\cite{OAIcounter}. We ask how large the coefficient in a linear bound must be when colours
are chosen from a common palette, from individual lists, or in response to successive offers.

For a finite simple graph $G$ let $h(G)=\max\{t:K_t\preceq G\}$, where $\preceq$ denotes the minor
relation. Write $\chi,\chl,\chp$ for the chromatic, list chromatic and paint numbers. In the painting
game each vertex starts with $M$ tokens. Lister marks a nonempty set of unpainted vertices, using a
token at each. Painter paints an independent subset of the marks. A vertex may be painted on its last
offer. The least winning $M$ is $\chp(G)$. Presenting list names one at a time gives
$\chi\le\chl\le\chp$. All four parameters are zero on the empty graph.

Norin and Steiner proved a linear bound for ordinary colouring in October 2026~\cite{NS}.
In December, Postle and Wood obtained the explicit bounds $200h$ for ordinary colouring and
$219h$ for list colouring, where $h=h(G)$~\cite{PWood}.
Our proof does not rely on either preprint and gives $\chi(G)<44.210h$ and $\chl(G)<48.618h$,
improving each of their explicit coefficients by a factor greater than $4.5$.
For the online game we obtain $\chp(G)<73.952h$, improving the explicit bound
$\chp(G)\le154.150h$ of our companion paper~\cite{PWpaint}.

\begin{theorem}\label{thm:main}
Every nonempty finite simple graph of Hadwiger number $h$ satisfies
\[
 \chi(G)<44.210h,\qquad \chl(G)<48.618h,\qquad \chp(G)<73.952h .
\]
If $h+1>e^{755}$, then $\chi(G)<43.911h$.
\end{theorem}

\begin{theorem}\label{thm:ranges}
If $K_P\not\preceq G$, $|G|\le P^{7/5}$ and $\log P\ge735$, then
\[
 \chi(G)<9.032603P,\qquad \chl(G)<9.032694P,\qquad \chp(G)<22.713533P .
\]
For every nonempty graph the following strict paint bounds hold at arbitrary order.
\[
\begin{array}{c|rrrrrrr}
h\text{ at most}&33&65535&e^{400}&e^{500}&e^{620}&e^{650}&e^{760}\\
\chp(G)/h\text{ less than}&10&20&38.79&41.39&44.21&44.99&47.39
\end{array}
\]
\end{theorem}

Kostochka's and Thomason's extremal bounds place the average degree of a $K_P$-minor-free graph
on the scale $P\sqrt{\log P}$~\cite{Kost,Thom}. Greedy colouring loses the square-root factor,
whereas Reed and Seymour proved $\chf(G)\le2h(G)$~\cite{RS}. Delcourt and Postle reduced the
ordinary linear bound to a colouring problem on small graphs~\cite{DP}. A linear list bound was
proved in~\cite{OAIlist}, and Gu and Xu gave a shorter proof~\cite{GX}.
For $\log P\ge740$, Postle and Wood proved that graphs of order at most $P^{6/5}$ with no $K_P$
minor are $\ceil{18.627P}$-choosable~\cite[Proposition 5.1]{PWood}.
Theorem~\ref{thm:ranges} lowers the list coefficient to $9.032694$ and increases the order range
to $P^{7/5}$ for $\log P\ge735$. The companion paper~\cite{PWpaint} gives $99.417h$ and $114.047h$ in the ordinary
and list settings.

On a small graph, a bound on the number of vertices missed by a fractional colouring can leave
a small set of high fractional chromatic number. We record which vertices reach each successive
stage. If one record has high fractional chromatic number, independent copies supply private
clique models which can be joined into the excluded minor. Staged sampling also appears in
Liu and Luo~\cite{LL} and in the small-graph list argument of Postle and Wood~\cite[Section 5]{PWood}.
Here the record must remain usable even when Lister chooses the next offer after seeing our
previous choices (Section~\ref{sec:small}).

On a large graph we assign the clique labels to lines of a projective plane, so that each pair meets
in a piece indexed by their intersection. When a piece is replaced, a mark left in each completed
branch preserves its earlier adjacencies, as in~\cite[Section 10.3]{PWood}. We allow different labels
to occur different numbers of times. This requires a separate terminal count for each label, together
with a bound on the total number of terminals that a dense junction can join. Sections~\ref{sec:reserve}--%
\ref{sec:assembly} also account for offers lost on paths and at their boundary. Section~\ref{sec:finite}
handles the small values of the excluded order.

\paragraph{Conventions and published inputs.}
Write $|G|=|V(G)|$ and $\dens(G)=e(G)/|G|$ for nonempty $G$. Clique orders and numbers of terminals are
integers. Terminating decimals denote exact rationals. All logarithms are natural unless a base is
indicated. A $k$-connected graph has more than $k$ vertices. A $j$-linked graph has at least $2j$
vertices and links any $j$ prescribed pairs of distinct terminals by vertex-disjoint paths. A rooted
clique model contains each of its designated roots in its own branch. Unless an assertion distinguishes
the three modes, $z$ denotes any one of $\chi,\chl,\chp$. A degeneracy order with at most $D$ earlier
neighbours gives $\chp\le D+1$. In each round take a maximal independent subset in order of priority.
Every refusal costs a distinct earlier neighbour which is painted in that round. In particular $z>m$,
for integer $m$, yields an induced subgraph of minimum degree at least $m$. Deleting $s$ vertices costs
at most $s$ by the same priority argument. For fractional colouring, let $K$ be the convex hull of
stable-set indicators. It is closed under coordinatewise decreases in the nonnegative orthant.
For a nonempty graph the last point $t\mathbf1$ of the diagonal in $K$ has $1/t=\chf$ by normalising
the weights of a fractional colouring. A supporting hyperplane there has nonnegative normal, which
can be scaled to vertex weights of total $1/t$ and weight at most one on each stable set. The
polytope is rational, so the optima may be chosen rational. The elementary path and matching facts
below can all be read in unit-capacity
networks by splitting each vertex into an input and an output joined by a unit arc. Augment integral flow
along residual paths until none remains. The vertices reachable from the source then give a cut
equal to the flow. This proves the disjoint-path and bipartite matching--cover forms used below.
Integer lower demands reduce to ordinary capacities by sending each lower demand first and balancing
the resulting supplies at an auxiliary source and sink. For a binomial count $X$ of mean $\mu$,
$\EE e^{sX}\le\exp(\mu(e^s-1))$. Optimising the exponential Markov bound gives lower and upper
tail exponents at deviation $a$ of at least $a^2/(2\mu)$ and $a^2/[2(\mu+a/3)]$, respectively.

Two explicit density bounds enter the estimates. If $K_P\not\preceq G$, then
\begin{align}
 \dens(G)&<30P\sqrt{\log P} &&(P\ge2),\label{eq:kost}\\
 e(A,B)&\le6400P\sqrt{|A||B|\log P}+(P-2)(|A|+|B|)
 &&(P\ge3).\label{eq:np}
\end{align}
The first is the explicit Kostochka estimate in \cite[Theorem 4.3]{DP}. For the second apply
\cite[Theorem 3.2]{NP} to the bipartite graph between disjoint sets $A,B$. For clarity, in its proof
$C=6400>1600(1+\log20)$. With $|A|\ge |B|>0$, \eqref{eq:kost} gives a vertex of $A$ of degree below
$60P\sqrt{\log P}$, within the required $(C/4)\sqrt{|A|/|B|}\,P\sqrt{\log P}$. In the last probability
estimate of that proof the exponent $-s\ell/(18P)$ is at most $-(C/1296)\log P$, which still gives a
factor smaller than $P^{-3}$. These are the numerical choices needed from the published argument.

For ordinary colouring we use $4\chi(G)\le |G|+3h(G)$ of B\"ohme, Kostochka and Thomason \cite{BKT}, and
Nguyen's theorem that at $\chi(G)\ge49k/16$ an induced $(k+1)$-connected graph retains at least
$\chi(G)-2k+2$ colours \cite[Theorem 1.1]{Ng}. When arbitrary $a$ roots have to be accommodated, an
$a$-connected graph with a $K_{2a}$ minor has a $K_a$ model at those roots \cite[(3.1)]{Kaw}. The
remaining published results are stated where used.

\section{Keeping the density on bounded order}\label{sec:density}
A minimum-degree subgraph may have arbitrarily large order. Repeatedly taking a denser side of a
separator works while the separator is cheap relative to the graph. At smaller orders we allow a few
edges across the cut. If even this cut is unavailable, expansion lets us join random sets of vertices
into disjoint branches whose minor is too dense.

Lin~\cite{Lin} obtains a $k$-connected subgraph on $O(P\log P)$ vertices at density at least a
sufficiently large constant times $k$, for $k\ge P$. Here the quantity we need to retain is a
specified fraction of the original density, as high as $49979/50000$ in the first application.

\begin{theorem}[Relative density localisation]\label{thm:local}
Let $u=\log P\ge u_0$, $K_P\not\preceq G$ and $\dens(G)=d_*\ge P$. There is a nonempty induced subgraph of order
at most $cPu^3$ and density at least $\gamma d_*$. The following parameters are admissible, where
$c(t)=2(6553600\cdot30)^2t^{16}+10^{60}$.
\[
\begin{array}{l|rrrr}
 &u_0&1/\tau&c&\gamma\\\hline
\text{junction}&735&420000&10^{107}&49979/50000\\
\text{district}&735&40000&10^{91}&.9915\\
\text{junction}&606&18750&c(18750)&.9908\\
\text{district}&606&900&c(900)&.809
\end{array}
\]
\end{theorem}
\begin{proof}
At order $n>P^4$ the Alon--Seymour--Thomas separator theorem \cite{AST} gives a separator of size at most
$P^{3/2}\sqrt n$, with both interiors of size at most $2n/3$. Put the separator on both sides and keep the
denser induced side. The sum of the side orders is at most $n(1+P^{3/2}/\sqrt n)$, and each side has order at
most $.8n$. Summing the relative losses backwards gives at most $P^{-1/2}/(1-\sqrt{.8})<10P^{-1/2}$.

Put $U=cPu^3$. At $U<n\le P^4$ write $x=n/U$, $d=2e/n$ and $\eta=\tau x^{-1/16}$. Seek a partition $A,B,X$ with
interiors of order at most $3n/4$, $|X|\le\eta n$, and $e(A,B)\le\eta dn$. The denser of the two sides including
$X$ retains a fraction at least $(1-2\eta)/(1+\eta)\ge1-3\eta$ of the density. Its order is at most
$(3/4+\tau)n<\beta^{16}n$, with $\beta=.9823$ at $735$ and $\beta=.9824$ at $606$. The losses sum backwards to
at most $3\tau/(1-\beta)$, because each split occurs at $x>1$. In every row the two sums are below $1-\gamma$.
The product of retentions exceeds one minus the sum of the losses, so $d\ge P$ at each split.

Suppose the required partition fails. Put $D=d/\eta$, $\lambda=\eta d$, $a=\lambda/D=\eta^2$, and let
$X$ consist of vertices of degree greater than $D$. Then $|X|\le\eta n$. From $G-X$ successively remove
a nonempty set of size at most half the current order if it sends fewer than $\lambda$ times its size in
edges to the rest. The union $W$ of the sets removed so far sends fewer than $\lambda|W|$ edges to the
current remainder when $W\ne\varnothing$. If $|W|$ first reaches $n/4$, it is at most $5n/8$. Then
$W,X,V(G)\setminus(W\cup X)$ give the desired partition. Thus the final induced graph $H$ has order
$N\ge n/2$, maximum degree at most $D$ and edge boundary at least $\lambda|S|$ for every $|S|\le N/2$.
In particular $\delta(H)\ge\lambda$.

For $F\subseteq V(H)$ of size $f\le a^2N/512$, prune $H-F$ by the same rule with threshold $\lambda/4$.
If the removed union first attains $N/4$, its size is at most $5N/8$. Its cut in $H$ has at least
$3\lambda|W|/5$ edges and at most $\lambda|W|/4+Df$, which is impossible since $Df/\lambda\le aN/512$.
At termination the expansion in $H$ therefore gives $|W|\le4f/(3a)$. The remaining graph $R$ misses at
most $4f/a$ vertices of $H$. Within $R$, balls of size at most $|R|/2$ grow by a factor at least
$1+a/4$. As $\log(1+a/4)\ge a/5$ and $\log N\le4u$, any two vertices can be joined in $R$ by a path
using at most $L=64u/a$ vertices.

Choose $s=\floor{\sqrt{N/D}}$ and $q=\floor{a^2N/(512sL)}$. Independently generate $q$ blocks of $s$
uniform vertices of $H$, sampled with replacement. Before seeing the next block apply the preceding
construction with $F$ the union of the branches already built. Discard occurrences outside $R$, then
join all surviving occurrences to the first by paths in $R$. An empty block contributes no branch. Each
branch uses at most $sL$ vertices. Thus $|F|\le qsL\le a^2N/512$, and the branches are disjoint.

For two raw blocks let $Z$ count adjacent pairs of positions and put $\pi=2e(H)/N^2$. Since $N/D\ge4$,
we have $\EE Z=s^2\pi\ge a/4$. Two pairs sharing a position have joint probability at most $\pi D/N$,
and disjoint positions give independent tests. Consequently
\[
 \EE Z^2\le\EE Z(1+2sD/N+s^2D/N)\le4\EE Z,\qquad
 \Prob(Z>0)\ge a/16 .
\]
Write $\mu=qsD/N$. Each vertex sees at most $2\mu$ neighbouring occurrences in all the raw samples,
except on an event of probability at most $N e^{-\mu/3}<a/1000$ by the binomial upper tail. Conditional
on the past branches, the probability of discarding any one fresh occurrence is at most
$4qsL/(aN)\le4a/512$. On the good count event, each discarded occurrence can destroy at most $2\mu$
adjacent block pairs. On its complement charge all pairs. The expected number of surviving adjacent
pairs is therefore at least
\[
 \binom q2\frac a{16}-\frac{4a}{512}qs\,2\mu-\frac a{1000}\frac{q^2}2
 > \frac{aq^2}{100}.
\]
Here $s^2D/N\le1$ and $q\ge100$. This use of the unconditional expected discard count permits arbitrary
dependence between the branches. Contraction now gives a minor of density greater than $aq/100$.

Here $N\ge Ux/2$, $P\le d<60P\sqrt u$ and $1\le x\le P^3/(cu^3)$. Thus $N/D\ge c\tau u^{5/2}/120>4$. Before
rounding, the block count is at least $\eta^6\sqrt{ND}/(32768u)>200$ since $c\tau^{12}>10^{18}$. Rounding down
costs at most a factor two, both in this bound and in $qsD/N\ge\eta^6D/(65536u)$. In particular
\[
 \mu\ge\frac{\eta^5P}{65536u}>60u,\qquad
 \frac{aq}{100}\ge\frac{\eta^8\sqrt{UxP/2}}{6553600u}>30P\sqrt u .
\]
For the first strict inequality, raising to the sixteenth power reduces the test to
$\tau^{80}e^u(cu^3)^5>(65536\cdot60u^2)^{16}$. Its ratio increases for $u>17$. Since $a\ge\tau^2P^{-3/8}$, the
count failure $Ne^{-\mu/3}$ is less than $a/1000$. In the last inequality the $x$ powers cancel and
$c>2(6553600\cdot30)^2\tau^{-16}$. These comparisons hold at the respective left endpoints. The resulting minor
contradicts \eqref{eq:kost}; hence every required split exists.
\end{proof}

\subsection{From retained density to disjoint paths}
Mader found highly connected subgraphs in dense graphs~\cite{Mader}. Bollob\'as and
Thomason proved that connectivity linear in $j$ suffices for $j$-linkage~\cite{BT}. Here the linkage must
accommodate terminals supplied later. A dense subset may itself have a small cut, so we
first minimise its order subject to a shifted density inequality. This makes every relevant cut
expensive and leaves enough surplus edges to invoke the terminal form of the Thomas--Wollan theorem.

\begin{lemma}\label{lem:core}
If $b$ is a positive integer and $\dens(G)\ge\mu\ge2b$, there is an induced $(b+1)$-connected subgraph
of minimum degree greater than $\mu$ and density greater than $(\mu+\sqrt{\mu^2-2\mu b})/2$.
\end{lemma}
\begin{proof}
Minimise $v=|H|\ge2b+1$ subject to $e(H)>\mu(v-b)$. The original qualifies. The clique edge bound rules
out $v=2b+1$, so deleting one vertex gives $\delta(H)>\mu$. At a nontrivial cut of size at most $b$,
each side including the cut has at least $2b+1$ vertices by minimum degree. Adding their minimality
inequalities gives $e(H)\le\mu(v-b)$, a contradiction. The clique bound also gives
$v>\mu+\sqrt{\mu^2-2\mu b}$, since the smaller quadratic root is at most $2b$. Now $e(H)/v>\mu(1-b/v)$
gives the claimed density.
\end{proof}

\begin{lemma}\label{lem:linked}
At density $\gamma j$, a graph contains an induced $(2j+1)$-connected, $j$-linked subgraph of order
greater than $6j$ and minimum degree greater than $\gamma j$. One may take $\gamma=21/4$ for every
$j\ge1$, and $\gamma=5.1441$ for $j\ge10^9$.
\end{lemma}
\begin{proof}
Use the minimal graph $H$ in Lemma~\ref{lem:core} with $b=2j$, $\mu=\gamma j$. Its order $m$ exceeds
$j(\gamma+\sqrt{\gamma^2-4\gamma})>6j$. If $H$ has a $j$-linked subgraph, Menger's theorem transports
any $2j$ terminals to distinct vertices of that subgraph, truncating paths at first entry and keeping
terminals already there. Thus $H$ itself is linked. Thomas and Wollan \cite[Theorems 1.1 and 1.6]{TW}
give a linked subgraph at minimum degree $5j$ on at most $10j$ vertices. For specified terminals,
$2j$-connectivity together with $e(H)-e(H[X])>5j(m-2j)$ gives linkage on the $2j$ terminals $X$. In the
second test the small-separation condition in their definition of a massed pair follows from
connectivity.

For $m\le10j$ the first test applies. For $m>10j$ and $\gamma=21/4$,
$(\gamma-5)j(m-2j)>2j^2>\binom{2j}{2}$, so the second applies. With $\gamma=5.1441$ the latter
calculation applies for $m\ge y_*j$, where $y_*=2+2/(\gamma-5)<16$. In the gap suppose no linked subgraph
exists, and successively peel
a minimum-degree vertex. For a current order $v$ up to $10j$ upper bounds on its degree are
\[
 \begin{array}{c|cccc}
 v &(0,3j] &(3j,4j] &(4j,8j] &(8j,10j]\\ \hline
 &v-1 &(v+5j)/3 &v/2+j &5j .
 \end{array}
\]
The middle bounds follow by contraposition from \cite[Theorem 4.1]{TW} and agree at $4j$. Their sum with
the outer bounds is at most $100j^2/3+7j/6$.
For $10j<v<y_*j$ a minimum degree of $v/2+j/1000$ would give a linked subgraph by sampling $10j$
vertices uniformly. Conditional on inclusion, each vertex has expected degree at least
$(10j-1)(v/2+j/1000)/(v-1)\ge5j+j/2000$. Hoeffding's inequality for sampling without replacement
\cite{Hoeff} bounds the probability of any shortfall below $5j$ by $16j\exp(-j/20000000)<1$ for
$j\ge10^9$. The first test would then apply. Peeling with the upper bound $v/2+j/1000$ gives, for
$m=yj$,
\[
 e(H)\le j^2\left(y^2/4+25/3+(y-10)/1000\right)+3j.
\]
Subtract the bracket from $\gamma(y-2)$. This concave quadratic exceeds $.015$ at both $10$ and $y_*$, whereas
$3/j\le3\cdot10^{-9}$. This contradicts the shifted density of $H$.
\end{proof}

A linked graph can join a group of terminals by spending one path on each terminal after the first.

\begin{lemma}[Knitting]\label{lem:knit}
In a $j$-linked graph of minimum degree at least $2j$, a partition of $M\le2j$ terminals into $g$
groups, $g_1$ of them singletons, can be realised by disjoint connected sets if $j\ge M-g+\ceil{g_1/2}$.
For groups of size at most $t\ge2$ with $M\le tn$, $j=(t-1)n+1$ suffices.
\end{lemma}
\begin{proof}
For a group of size $s\ge2$ choose a centre and $s-2$ fresh neighbours of the centre. Pair the other
$s-1$ terminals bijectively with the centre and these neighbours. Pair singletons among themselves,
adding a dummy if necessary. All ends can be chosen distinct since at most $2j$ are used and each centre
has $2j$ neighbours. Link the pairs (padding with unused vertices if needed), keep the singleton
vertices alone and add the centre edges. A nonsingleton group uses $s-1\le(1-1/t)s$ pairs. A singleton
uses half a pair before rounding.
\end{proof}

\begin{corollary}\label{cor:critical}
A noncomplete $r$-contraction-critical graph has connectivity $s>2(r-1)/23$. Whenever this guarantees
$s\ge10^9$ it also has $s>10(r-1)/113$.
\end{corollary}
\begin{proof}
Here every proper minor is $(r-1)$-colourable. The graph is connected and has minimum degree at least
$r-1$. If a cut of minimum size $s$ separates two interiors and $r-1-s\ge2\gamma s$, each interior has
density at least $\gamma s$. In each use Lemma~\ref{lem:linked}. Menger gives disjoint paths from all
cut vertices to the chosen junction on either side. Indeed, deleting fewer than $s$ vertices leaves the
graph connected, and a path to the cut stays on its side until first contact.

Partition the cut by repeatedly removing a maximal independent set. Every two classes see one another.
On either side knit the access ends by classes using Lemma~\ref{lem:knit} with $j=s$. Contract the
resulting connected classes on one side and delete unused vertices there. This is a proper minor (the
nonempty interior is deleted or contracted into the cut), and its contracted cut is a clique. Do the
same on the opposite side. Permute the colours of the two $(r-1)$-colourings to agree on the classes,
then lift and glue. This contradicts criticality. Thus $s>(r-1)/(1+2\gamma)$, first with $\gamma=21/4$,
then with $\gamma=5.1441$.
\end{proof}

Kawarabayashi and Yu~\cite[Theorems 2 and 3]{KY} give a stronger connectivity bound. Indeed, if
$s<r/8$, each shore at a minimum cut has minimum degree at least $r-1$ off the cut, and a
separation of order below $s$ separating a nonempty interior from the whole cut on that shore
would also separate the original graph. Their Theorem~2 with $k=r$ and $\ell=s$ therefore knits
the same partition on both shores, yielding $s\ge\ceil{r/8}$ by the gluing argument above.
The explicit comparisons in Section~\ref{sec:assembly} use only Corollary~\ref{cor:critical}.

\subsection{Joining groups of terminals directly}

When a label occurs in several pieces, joining its terminals in pairs spends one path on each
terminal after the first. A junction which accepts whole groups at once can be cheaper. The
following density bound will let us choose between the two costs. It uses the massed-pair method
of Thomas and Wollan~\cite{TW}.

Call $(H,X)$ \emph{knitted up to arity $a$} if every partition of $X$ into sets of size at most $a$ has disjoint
connected realisations, one containing each part. An $m$-terminal junction has at least $m$ vertices and has
this property for every $X$ of size at most $m$. Unused terminals may be padded as singleton parts.

\begin{theorem}\label{thm:knit}
Let $m\ge10^9$ and $2\le a\le m/10^6$ be integers. Every graph of density at least $4.0701m$ contains an induced
$(m+1)$-connected $m$-terminal junction for arity $a$.
\end{theorem}
\begin{proof}
Use the induced minimal core $H$ from the proof of Lemma~\ref{lem:core}, with shift $m$ and
$\mu=4.0701m$. Write $v=|H|$ and $D=4m+8a$. We have
\[
 \kappa(H)\ge m+1,\qquad \delta(H)>\mu,\qquad e(H)>\mu(v-m).
\]
Fix $m$ terminals $X$ and a partition into parts of size at most $a$. Smaller terminal sets can
be padded with singletons. If $v\le2\floor{\mu}$, apply Lemma~\ref{lem:short-junction} with
$D'=\floor{\mu}\ge D$. By Menger's theorem there are $m$ disjoint paths from $X$ to the
junction it supplies. Pin the terminals already there, truncate the paths at first entry, and
join their ends according to the prescribed partition.

If $v>2\floor{\mu}$, then $(\mu-D)(v-m)>\binom m2$, since
\[
 (4.0701-4-8/10^6)(2\cdot4.0701-1-2/10^9)>1/2.
\]
Deleting the at most $\binom m2$ edges internal to $X$ leaves more than $D(v-m)$ edges incident
with $V(H)\setminus X$. No separator of order below $m$ cuts off a nonempty interior from $X$.
These are the two hypotheses of Lemma~\ref{lem:massed-junction}, which realises the partition in $H$.
\end{proof}

There is also a direct deduction from Kawarabayashi and Yu~\cite[Definition 4 and Theorems 8--9]{KY}.
In the first case their Theorem~8 applies with $\ell=m$, $\alpha=4.0701$ and $T=\varnothing$,
since $\delta(H)\ge1+\floor{\alpha m}$ and $v\le\ceil{2\alpha m}$. It supplies a knitted
subgraph for the prescribed part sizes, to which the same Menger paths lead. In the second
case the edge count above also holds with $4m$ in place of $D$. Thus $(H,X)$ is
$(4,m)$-massed in their sense, and their Theorem~9 permits arbitrary part sizes.
Appendix~\ref{app:junctions} proves the two bounded-arity lemmas used here independently.

\section{Cumulative thinning on small graphs}\label{sec:small}
Sampling an independent set in stages is used in Liu--Luo~\cite{LL} and
Postle--Wood~\cite[Sections 4--6]{PWood}. For painting we also need to follow vertices
that were offered a colour and survived, even when the next offer depends on earlier outcomes.
The fractional inequality supplies an independent set with a useful marginal at every vertex.
A termination test based only on the number left overlooks a small set of high fractional
chromatic number. We locate such a set in a connected leaf, take independent copies there, and
use their private branch models to contradict the excluded minor. The first assertion of
Theorem~\ref{thm:ranges} follows once the total offer budget is counted.

\paragraph{Fractional extraction.}
For integer $b\ge1$, if $\chf(J)>49b/16$, some $b$-connected induced graph has fractional chromatic
number at least $\chf(J)-2b$. Indeed choose a common denominator $s$ for optimal fractional colourings
of all induced subgraphs of $J$. Replacing each vertex by an $s$-clique converts each of those
fractional optima into an ordinary chromatic number $s$ times as large. To see this, take integer
multiplicities of the independent sets, assign $s$ distinct names to each fibre, and conversely project
each colour class with weight $1/s$. Apply Nguyen's theorem at $sb$ in the blow-up. The projection of
its witness has more than $b$ vertices. Deleting fewer than $b$ base vertices deletes fewer than $sb$
clones, so the projection is $b$-connected. The whole blow-up of that projection contains the witness
and has the claimed chromatic number after division by $s$.

\subsection{Permanent records and disjoint obstructions}
Let $n_0=P^{7/5}$ and $u=\log P$. In the main schedule take $\epsilon=10^{-7}$, $\delta=10^{-5}$,
$J=(1+\delta)/(1-\delta)$ and cleanup rank $R=P/(10^{12}u)$. Use $r_0=2P$ by \cite{RS}. A vertex progresses from
a fractional pool to the next when its quota of missed offers expires. Its membership in the record of each
completed stage is permanent.

At a stage with fractional chromatic number at most $r$, we may limit the number of vertices served in one draw.
A distribution on stable sets of its marked pool can have every marginal exactly $1/r$, by padding and thinning
any optimum fractional colouring. Partition each outcome into blocks of size at most $B=\lceil n_0/(\delta
r)\rceil$, giving each block the old probability. The total mass is at most $1+\delta$ since the split adds mass
at most $\mathbb E|I|/B$. Pad and divide by $1+\delta$. Each eligible vertex now has marginal $1/((1+\delta)r)$
and a single move serves at most $B$ vertices. The first rank is $2P$ by Reed and Seymour. Their fractional
bound also applies separately to every induced pool and to the duals below.

Let a stage reduce the cumulative target from $x_0$ to $x$, with $A=\log(x_0/x)$. A vertex with conditional
service probability $b$ graduates after $\lceil A/((1-\delta)b)\rceil$ missed eligible offers. Its membership in
the graduate set $U$ is permanent. For the offline games use successive bins with $b=1/((1+\delta)r)$. For
lists, first distribute distinct names independently between the bins in proportion to their quotas, using
$1+\delta$ times the total plus an integer ceiling. Fix a successful partition before running the experiments. A
bin with quota $N$ has shortfall probability at most $\exp(-\delta^2N/3)$ per vertex. For an adversarial online
game, all pools are tested after seeing the marks and before drawing the round's label. Stop on the first
illegal pool, on exhaustion, or on termination. A fixed winning Lister has finite horizon since every nonempty
round uses a token. The binomial tail estimates here also follow directly by exponential Markov applied to the
Bernoulli product moment.

For any fixed weights $0\le a_v\le1$ and a stage of threshold $r$, there is a common tilt $\theta$ satisfying
\[
\mathbb E\exp(\theta a(U))\le\exp(\theta x a(V)),\qquad
 \theta\ge\frac{\delta^2 r}{4n_0},\qquad \theta\le\epsilon/20 . \tag{G}\label{eq:cumulative}
\]
The moment bound also holds at every smaller nonnegative tilt by convexity. In fact $r\le2P$ and $P^{2/5}>10^8$
here. To prove \eqref{eq:cumulative}, put $\alpha_j=1-(1-\delta)b_j$ and give each tracked vertex with $\ell$
offers left at $j$ capital $a_v\alpha_j^\ell\prod_{k>j}\alpha_k^{N_k}$ through the target stage. Painting
cancels its capital and graduation at the target freezes it. Intermediate graduations preserve it. For vertices
exposed on the current step, write $Y$ for the served sum of their old capitals divided by their respective
$\alpha_j$. The increment is $(1-\delta)\mathbb E[Y\mid\text{past}]-Y$. A label that can debit these vertices
serves at most $B$ of them. Thus $Y\le D_0=B/\min\alpha_j$, $\min\alpha_j\ge1/2$. Take $\theta=\delta/D_0$. The
chord bound for $\exp(-\theta Y)$ and $1-e^{-\delta}\ge\delta-\delta^2/2$ give conditional exponential gain at
most one. Initial capital is at most $x a(V)$. Freezing at a stop proves \eqref{eq:cumulative}, including for a
final handoff target at which no new rank is asserted.
For lists we process each vertex on its first quota of eligible names in its bin. For painting we test all
nested pools after Lister has marked, and then draw a label. Its probabilities are specified below. Capitals are
frozen on a stop. For a bound uniform over all draws through stage $i$, take the largest block size up to $i$;
ranks decrease, and a later label cannot debit an earlier vertex. This gives a single tilt for every fixed
weight vector tested at that stage.

The following construction fixes all the graph tests independently of the colour draws. It matters because a
cut, a dual vector or a neighbourhood chosen \emph{after} the experiment cannot be inserted into
\eqref{eq:cumulative} as though it had been fixed beforehand.

Use a regular pair cover with $v$ groups, $q$ blocks and $h$ occurrences of each label. For a plane of order
$d$, $(v,q,h)=(d^2+d+1,d^2+d+1,d+1)$. Order one is the triangle. For all pairs on $v$ groups, $q=\binom v2$ and
$h=v-1$. In either case each block has relative load $h/q$. Set $w=hP/q$, $m=hP$, $\beta=qx$ and
$\Gamma=5.1441$. Use lower bounds $L,C,S$ for
\[
(1-x)^q,\quad(1-2x)^q,\quad
 \frac{1-(1-x)^q}{qx}=\int_0^1(1-tx)^{q-1}\,dt .
\]
We use the odd Bonferroni sum through degree seven, including complete expansions for smaller degrees. On the
infinite tail use $L=1-\beta$, $C=1-2\beta$, $S=1-\beta/2$. Set
\[
k'=(C-2\epsilon)^{-1},\quad
 d'=\frac{g_h+2\epsilon}{L-2\epsilon},\quad
 B'=k'\beta+3\epsilon ,
\]
\[
W=\max\left(d'\beta+4\epsilon,\frac{2+8\epsilon}{S-3\epsilon}\right),\qquad
 T_b=\max(49B'/16,\ 2B'+W+3\epsilon)+\epsilon . \tag{T}\label{eq:stage}
\]
Here $g_h=2\min\{\Gamma(h-1)/h,4.0701\}$. On the infinite tail take the uniform value $g_h=2(4.0701)$. The stage
certifies $r_{\rm next}=T_b w$. Rounding this rank upwards is permitted.
\begin{enumerate}
\item Split the \emph{original graph} at separators of size below $k=\lceil k'm\rceil$ until a leaf has order at
most $k$ or is $k$-connected. The sum of positive excesses $(|D|-k)_+$ at a level is at most $n$ and the depth
is at most $n$, giving at most $2n^2+1$ nodes. By \eqref{eq:cumulative} all separators and small leaves contain
fewer than $b=\lceil(k'\beta+2\epsilon)w\rceil$ graduates, off the exceptional events bounded below. In
particular $b\le B'w$. If a record's fractional rank exceeds $T_bw$, fractional extraction yields a
$b$-connected induced witness of rank greater than $Ww$.
\item A witness cannot straddle a tested cut or fit in a small leaf. Against a losing list assignment or winning
Lister some stage has $\Pr(\chi_f(U)>r_{\rm next})\ge1/(2s_0)$ where $s_0$ is the stage count. Indeed the first
pool is legal, later pools belong to the preceding permanent records, and $\lceil2Ru\rceil$ eligible cleanup
offers of fractional rank $R$ miss a fixed vertex with probability at most $e^{-2u}$. This also holds online
after accounting for the cleanup label. Hence some fixed $k$-connected leaf has probability at least
$\xi=1/[4s_0(2n^2+1)]$ of supporting rank above $Ww$. This leaf contains a fixed subgraph of minimum degree at
least $\lceil d'm\rceil$. Otherwise fix a degeneracy order in the leaf. Every predecessor set has graduate mean
parameter at most $d'\beta w+1$. Applying \eqref{eq:cumulative} and greedy colouring contradicts the leaf event,
since its failure probabilities sum to less than $\xi$.
\item Run $q$ independent copies of the experiment on the fixed leaf. Write $E_j$ for the event
that its graduates in copy $j$ support fractional rank above $Ww$. On $E_j$ choose a dual of
mass $Ww$ using only this copy and scale its weights accordingly. Give it zero weights otherwise.
Assign every vertex in the union of the records independently and uniformly to a copy containing
it, and let $M_j$ be the dual mass owned by copy $j$.

Fix a successful realisation of copy $j$. The other copies retain their original independent
laws. After $c$ hits from them, with $\ell$ copies left, use the forecast
$f_\ell(c)=\mathbb E[(c+Z)/(1+c+Z)]$, where $Z\sim{\rm Bin}(\ell,x)$.
On revealing the next record $U$, the binomial recursion changes the weighted forecast by
$\sum_v a'_v(1_{v\in U}-x)$ with predictable $0\le a'_v\le1$.
Equation~\eqref{eq:cumulative} controls its exponential moment. The initial forecast is at most
$(1-S)Ww$. Revealing the ownership choices at the end and using $e^{\lambda a}\le1+\theta a$
for $0\le a\le1$ and $\lambda=\log(1+\theta)$ gives
$\mathbb E e^{\lambda(Ww-M_j)}\le e^{\theta(1-S)Ww}$ on this fixed realisation.
Since $\lambda\ge(1-\epsilon/20)\theta$, the conditional lower tail is at most
$e^{-\epsilon\theta w}$. Integration over the successful realisations gives
\[
 \Pr\bigl(E_j\cap\{M_j\le(S-2\epsilon)Ww\}\bigr)\le e^{-\epsilon\theta w}.
\]
In a block of size $\ell$ each group receives at most $\ceil{P/v}$ labels, so it needs at
most $\ell\ceil{P/v}\le w+\ell$ private branches. The slack in \eqref{eq:stage} absorbs this
rounding since $2\ell\ll\epsilon w$. Reed--Seymour gives the requested minor on the owned
vertices. The private branches from different copies are disjoint.
\item Test fixed neighbour sets of sizes $k$ in the leaf and $\lceil d'm\rceil$ in the dense subgraph. For each
disjoint family of $k$ singleton or edge objects used below also test its surviving count. The probability
estimate for survival uses conditional exposure of copies. Give an untouched object a forecast of being ruined
by the remaining copies using independent artificial hazard $a=x$ for a singleton and $a=2x$ for an edge. The
actual hit indicator is bounded by the sum of record indicators at its endpoints. On revelation, the difference
from the forecast is bounded above by a sum of centred vertex indicators as in \eqref{eq:cumulative}. The
coefficient on each endpoint of an untouched object is the probability of no future artificial hit, hence at
most one. Disjointness prevents coefficient accumulation. The initial ruined forecast is at most $(1-L)$ times
the family size for singleton tests, or $(1-C)k$ for mixed objects. Consequently each respective survival
fraction is at least $L-\epsilon$ or $C-\epsilon$ outside its exceptional event.
\item Enumerate pairs of open-neighbourhood unions generated on either shore by at most
$\lceil100(n/k)\log(2n)\rceil$ vertices apiece, each union of size at least $k$. For two such unions use
singletons in their intersection and outside their union, up to $k$ objects. If they give fewer, complete to $k$
with matching edges between their exclusive parts. A smaller matching gives a vertex cover that, together with
the singletons, separates two nonempty remainders by fewer than $k$ vertices. Now suppose a separator of size
less than $m$ splits the surviving leaf. Each interior vertex has more than $0.035k$ neighbours in its interior
by $(L-\epsilon)k-m>0.035k$. Independent uniform samples within the two interiors give open dominating sets
within the displayed size bound, by the union bound. Their unions avoid the opposite interiors. Every untouched
certificate object must therefore meet the separator, whereas $(C-\epsilon)k>m$. The surviving minimum degree
also exceeds $m$, so the surviving leaf is $m$-connected.
\item The surviving dense subgraph has minimum degree above $g_h m$ and positive order by the neighbour tests.
At the pair threshold use Lemma~\ref{lem:linked} with $j=(h-1)P$; at the other threshold apply
Theorem~\ref{thm:knit} with $a=h$ and $m=hP$. The latter hypothesis holds throughout, since $h/m=1/P$. Choose
disjoint exits for the $m$ private representatives, each of which has at least $m$ neighbours outside the union
of records. Transport the exits to the junction in the $m$-connected surviving leaf. At the pair threshold knit
by Lemma~\ref{lem:knit}, using $(h-1)P$ pairs. At the direct threshold realise the entire partition there. Each
label is now connected, and each pair has a prescribed adjacency in a common block. This is a $K_P$ minor.
\end{enumerate}
In the cut test, a matching on the two exclusive parts exists because a smaller cover, together with the
singletons, would separate the two sets of at least $k$ vertices. Certificate objects need not be chosen after
the record is observed. For both sorts of cover, vertices in the same label group also meet in a block.

\paragraph{Simultaneous tests.}
Write $r$ for the current absolute rank. On the finite prefix $w>r/32$, $h<50P/r$, $x_{\rm prev}/x>1.001$, and
$qx<.34$. These inequalities persist on doubling the plane order, using $1/(d+1)<(d+1)/(d^2+d+1)<1/d$. Since
$r>R$, there are fewer than $3u$ stages, $q<2(50P/R)^2$, and $\log(1/\xi)<3u$. For every fixed test the exponent
after integer allowances is at least
\[
 T=\frac{\epsilon\delta^2 r^2}{128n_0}.
\]
Indeed $\theta\ge \delta^2r/(4n_0)$; the ownership gap in the exponential estimate exceeds $\epsilon w$, and the
fixed neighbour and object families have order at least $w$. The union bound for the pairs of dominating samples
and the other fixed tests has log count below $1000e^{2u/5}u^2$: use $k\ge2P$, $n\le e^{7u/5}$ and the displayed
sample length. The sum of this entropy and $q\log(1/\xi)$ is below $T/2$. The comparison holds at $u=735$ and
improves thereafter by monotonicity of $e^{u/5}/u^4$ and $e^{3u/5}/u^5$. Also $2h\ll\epsilon w$ since
$2q\ll\epsilon P$. The $q$ fixed-leaf events occur together with probability at least $\xi^q$.
The sum of the unconditional probabilities of the bad tests, including the $q$ joint events
in the ownership estimate, is smaller than $\xi^q$. Hence some outcome satisfies all the tests
and every $E_j$. Every nonempty full-schedule bin has quota above $.0009R$, enough for the
binomial list tests. This proves the stage
implication, including its use against a fixed winning Lister.

\subsection{Computing the offer budgets}
The finite target grid starts at $1/12$. Multiply each next target by $63/64$ and round it down to the grid of
denominator $10^{15}$. Try every prime-power plane order through 4096, the triangle, and all pairs on four
through nine groups when $0.12\le qx\le0.33$. Keep only strict improvements of the best rank so far. Formula
\eqref{eq:stage} is evaluated before rounding $r_{\rm next}/P$ up to denominator $10^{11}$. The choices
constitute a certificate of attainable prices. An optimality assumption about this finite search is unnecessary.

For both modes attach the uniform $\beta=.21$ plane tail at $d=4096$. Discard prefix records below the
attachment rank or beyond the attachment target. After attachment repeatedly double $d$ and use the
\emph{unrounded} uniform $T_b(d+1)P/(d^2+d+1)$ until rank at most $R$. If $c_t$ denotes the tail's uniform
$T_b$, then $2<c_t<3$, $r_{\rm next}/P<c_t/d$ and the next log gap is below $\log4$. The offline normalized sum
through the last finite gap is $J\sum_i(r_i/P)A_i$. The tail adds at most $2Jc_t\log(4)/d$. Cleanup and ceilings
add at most $2\cdot10^{-12}+\epsilon$. Lists take another factor $1+\delta$ and final $\epsilon$ allowance.

Online, choose nondecreasing speeds $g_i$, $g_{-1}=0$. A label $i$ serves the union of all marked vertices at
stages $i$ and later, including cleanup. Its unnormalized mass is $(r_i/P)(g_i-g_{i-1})$. Write $M$ for an upper
bound on their sum and assign label probabilities by scaling by $(1-10^{-6})/M$. Give the remaining probability
to cleanup. Thus active stage $i$ receives conditional service probability
\[
b_i=\frac{(1-10^{-6})g_i}{(1+\delta)MP}.
\]
For finite blocks put $z_i=(r_i-r_{i+1})/P$. Merge two consecutive blocks when their ratios $(\sum A_i)/(\sum
z_i)$ would give decreasing speeds. Use the outward square root of each resulting ratio, clipped at
$g_*=\sqrt{2d\log(4)/c_t}$ rounded upwards. This is a feasible sequence. The cost is evaluated at the actual
rounded speeds, so optimality or unbiased rounding is not required. On the tail the speeds are $g_*t^j$ with
$t=1414214/10^6$. Beyond the first tail increment the extra mass is at most $(c_t/d)g_*(t-1)/(2-t)$ and the
remaining duration is at most $(\log4/g_*)t/(t-1)$ by geometric summation. If $H_0$ denotes the resulting upper
estimate on $\sum A_i/g_i$, the price is at most
\[
J M H_0/(1-10^{-6})+2\cdot10^{-12}/10^{-6}+\epsilon .
\]
Cleanup can use its own label on any eligible mark. The conditional miss probability through its quota is at
most $e^{-2u}$ even if none of the other labels paints a cleanup vertex. The $\epsilon P$ allowance exceeds the
at most $3u+2$ stage and final ceilings. There are 992 finite transitions including attachment. The resulting
upper endpoints, rounded outwards to nine decimal places, are $9.032602682$, $9.032693108$ and $22.713532750$,
in units of $P$. For lists we multiply the unrounded offline cost by $1+\delta$ and add $\epsilon$ for final
rounding. The tighter six-decimal inequalities in Theorem~\ref{thm:ranges} follow. The exact targets, ranks and
speeds are recorded in the numerical certificate.

\paragraph{The smaller ordinary cutoff.}
For $u\ge606$ run the same grid with $\epsilon=10^{-4}$, $\delta=10^{-3}$ and $R=P/(10^5u)$. Recompute all ranks
at these parameters. The same 992-step construction and the same concentration formula apply. Even at $u=606$,
$T/(1000e^{2u/5}u^2)>3\cdot10^{15}$ for $r\ge R$. Cleanup costs $2\cdot10^{-5}P$ and all stage ceilings together
cost less than $10^{-7}P$, since $3u+2<10^{-7}P$. Including both gives an upper endpoint of $9.054383267P$, and
we use the convenient price $9.054464P$. Where a list bound on a bounded auxiliary core is needed, binning once
more gives $(1+\delta)9.054464P+\epsilon P$. Only an ordinary large-graph induction is needed at this cutoff.

\section{A finite density bridge}\label{sec:finite}
The recursive construction uses an additive reserve which is harmless at large clique order. To
remove it uniformly we need a density bound over the initial orders. In a dense neighbourhood a
disconnected random block either has a small component or separates many pairs.
For the latter event it pays to distinguish several thresholds of common neighbourhood size.

\begin{theorem}[Finite density bridge]\label{thm:bridge}
For each column of the following table, a nonempty graph of density at least $DH$ contains a $K_H$
minor whenever $65536\le H\le e^{u_0+.001}$.
\[
\begin{array}{c|rrrrr}
 u_0&400&500&620&650&760\\
 D&19.39&20.69&22.10&22.49&23.69\\
 \text{strict lower bound on block surplus}&.000295&.000279&.000264&.000172&.000200
\end{array}
\]
\end{theorem}
\begin{proof}
Put $d=D-.01$ and $d_0=\floor{DH}\ge dH$. Among nonempty minors of density at least $d_0$,
minimise order and then size. The witness has exactly $d_0|V|$ edges. Contracting an edge loses
one plus its number of common neighbours, so every edge has at least $d_0$ common neighbours.
There are no isolated vertices. A minimum-degree vertex has at most $2d_0$ neighbours.
They induce a graph $J$ of order $d_0<N\le2d_0$ and minimum degree at least $d_0$.

In an $N$-vertex graph of minimum degree at least $(1-q)N$, take $\floor{N/b}$ disjoint $b$-blocks
of a uniform random permutation. Each block misses in expectation at most $Nq^b$ vertices, where
a missed vertex has no neighbour in the block. Discard a block if disconnected or if it misses
more than $Nq^b/\eta$ vertices. If $D_b$ bounds disconnection, its discard probability is at most
$D_b+\eta$. Conditional on a first good block, a second block has no edge to it with probability
at most
\begin{equation}\label{eq:missing}
 \pi=\big[(N/(N-b))q^b/\eta\big]^b.
\end{equation}
Indeed the second block is uniform on the remaining vertices. Remove one endpoint of every
nonadjacent pair of good blocks. For $M=\floor{N/b}$ the expected number left is at least
$M(1-D_b-\eta)-\binom M2\pi$.

The parameter choices below satisfy $b\le L\le N/H$, $N/(N-b)<1.00004$, $M<6H$, and
$(1.00004q^b/\eta)^b<e^{-(u_0+.001)}/20000$. Hence the pair charge per block is below
$3/20000$. A sufficient condition for at least $H$ surviving blocks is
\begin{equation}\label{eq:finitecondition}
 1-b/L-D_b-\eta-.001>0 .
\end{equation}
Indeed $M\ge LH/b-1$, and $(LH/b-1)(b/L+.0008)>H$ since $L\ge b$ and $.0008H>2$.
These connected mutually adjacent blocks form the desired minor.

\paragraph{Common-neighbour thresholds.}
For $v\in J$ write $B=N_J(v)$. For every tuple $(C_j,A_j,b,\eta)$ in the cluster table, fewer than
$C_jH$ nonneighbours $x\ne v$ have fewer than $A_jH$ neighbours in $B$, unless the desired minor
already exists. Otherwise restrict to $\ceil{C_jH}$ such vertices. Since $|V(J)\setminus B|\le d_0$
and $\delta(J)\ge d_0$, each misses at most $A_jH$ vertices there, counting itself. In this cluster
the missing proportion is at most $q=A_j/C_j$. A random pair is nonadjacent with probability at most
$q$, and then all other $b-2$ draws miss its common neighbours with probability at most
$(2q)^{b-2}$. Thus take $D_b=\binom b2 q(2q)^{b-2}$ and $L=C_j$ in \eqref{eq:finitecondition}.
The cluster rows pass this test. We can therefore use all the resulting bounds for the same $B$.

Fix an order window $L\le N/H\le U$ and a nonadjacent pair $v,w$. Write
$c=|B\cap N_J(w)|/H$ and $m=b-2$. First make $m$ independent draws from the $N-2$ remaining
vertices. Conditioning on distinctness costs a factor at most $1.002$, since the collision
probability is at most $\binom m2/(N-2)$. For $e\le c\le e+.2$ on the mesh $e=0,.2,.4,\ldots$ set
\[
 a_0=e,\qquad a_j=\max(e,A_j),\qquad x_j=(d-C_j-e-.2)_+,\qquad H_m(s)=(1-s/U)^m .
\]
An upper bound on the probability of having no sampled path of length at most three is
\begin{equation}\label{eq:telescope}
 F(e)=H_m(a_{\rm last})+
 \sum_j\big[H_m(a_{j-1}+x_j)-H_m(a_j+x_j)\big].
\end{equation}
To see this, reveal which positions landed outside $B$ and the vertices at those positions.
At level $j$ at least $x_jH$ vertices of $N_J(w)\setminus B$ have at least $A_jH$ neighbours
in $B$. A hit on one gives at least $\max(c,A_j)H$ possible inside vertices completing a path,
using common neighbours or the neighbours of the chosen hit. The sets of eligible outside
vertices are nested. With $k$ inside draws use the decreasing conditional bounds
$(1-(a_j/U)/\beta)^k$, where $\beta=|B|/(N-2)$. The virtual mass $a_j/U$ is at most the actual
available inside mass. Subtract successive differences of these bounds for all thresholds hit,
starting at $a_0$. Upon averaging, a difference on \emph{missing} an outside set of mass $x$ is
$(1-a_{j-1}/U-x)^m-(1-a_j/U-x)^m$. It decreases with $x$, so replacing $x$ by $x_j/U$ is an
upper bound. The unconditional differences telescope to \eqref{eq:telescope}.
Above the last threshold use the common-neighbour bound $H_m(A_{\rm last})$. The mesh through
$\ceil{5A_{\rm last}}/5$ covers this bound as well.

Put $q=1-d/U$. Conditional on the pair, its probability of separation within a uniform block is
at most $\rho=\min((2q)^m,1.002\max_e F(e))$. The first term counts its common neighbours directly.
For a specified vertex of the block its internal degree dominates $\mathrm{Bin}(b-1,p_0)$,
$p_0=d/U-.00004$. The loss of at most $b$ neighbours reduces the conditional probability at each
draw by at most $b/N<.00004$. Couple the successive indicators with independent uniform draws. A component with
fewer than $f$ vertices contributes at least one to the sum of $\mathbf1_{i\le f-2}/(i+1)$
over its vertex degrees $i$. Otherwise disconnection separates at least $f(b-f)$ pairs. Thus
\begin{equation}\label{eq:disconnect}
 D_b=b\sum_{i=0}^{f-2}\frac{\binom{b-1}{i}}{i+1}p_0^i(1-p_0)^{b-1-i}
       +\frac{\binom b2 q\rho}{f(b-f)} .
\end{equation}
For each endpoint the complete rational input consists of the rows in the accompanying certificate. The
following table gives the number of cluster tests, the number of order windows and the minimum of the left side
of \eqref{eq:finitecondition}, rounded down. Window endpoints start at $d=D-.01$ and end at $2D$ with
consecutive intervals sharing their endpoint.
\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}\toprule
$u_0$&$D$&Clusters&Windows&Minimum surplus\\\midrule
400&19.39&29&6&0.000295690162\\
500&20.69&29&7&0.000279770568\\
620&22.10&28&9&0.000264225147\\
650&22.49&28&10&0.000172285845\\
760&23.69&29&9&0.000200851508\\
\bottomrule\end{tabular}\end{center}
At $u_0=620$, the window $[22.09,27.90]$ uses $b=22$, $f=4$ and $\eta=.00281$.
The 28 cluster tests span $C=11.1$ to $C=22.3$ and $A=.03$ to $A=4.95$.
Each disconnection and missing-pair test is evaluated by the rational formulae above.
\end{proof}

\begin{corollary}\label{cor:finite}
The finite-order assertions of Theorem~\ref{thm:ranges} hold.
\end{corollary}
\begin{proof}
A density threshold $DH$ forcing $K_H$ yields a vertex of degree less than $2DH$ in every
nonempty subgraph under exclusion, hence $\chp\le\ceil{2DH}$. For $H\ge65536$ the latter is
less than $(2D+.01)(H-1)$ in each column. Take $H=h(G)+1$. The endpoints include this next
integer since $e^{u_0+.001}-e^{u_0}>1$.
Here are the smaller-order details. Let $U_j(s)$ bound the number of edges at order $s$ excluding $K_j$.
Start with $U_2(s)=0$ and $U_j(s)=\binom s2$ for $s<j$. At $s\ge j$ initialise $c=\min(\binom
s2-1,U_j(s-1)+s-1)$ and iterate
\begin{equation}\label{eq:edge}
 c\ \longleftarrow\
 \min\left\{c,\ U_j(s-1)+1+
 \max_{1\le r\le\floor{2c/s}}\floor{2U_{j-1}(r)/r}\right\},
\end{equation}
where the maximum includes zero. Store its stationary integer value. Each iterate majorises the true
edge count $e$. Indeed, if $e>U_j(s-1)$ there is no isolated vertex, and contracting any edge shows that
it has at least $e-1-U_j(s-1)$ common neighbours. The minimum-degree neighbourhood has
$r\le\floor{2c/s}$ vertices, excludes $K_{j-1}$ (the centre supplies an apex), and has minimum degree at
least that common-neighbour count. This implies the update. The finite test is
\[
 2U_{H-1}(s)<ds\quad(d<s\le2d),\qquad d=c_0(H-1)-1 .
\]
It holds for $c_0=5$, $3\le H\le34$, and for $c_0=10$, $3\le H\le100$, by integer iteration of
\eqref{eq:edge} through $j=99$, $s=2000$. The minimum-degree neighbourhood reduction at the start of the
theorem would violate this test for any minor-minimal witness at density $d$. Thus the respective paint
bounds are $10(H-1)-2$ and $20(H-1)-2$. At $H=2$ the graph is edgeless.

\begin{table}[htbp]\centering\small
\caption{Block choices for $100\le H\le65536$.}\label{tab:short}
\begin{tabular}{@{}rrrrr@{}}\toprule
 $L$&$U$&$b$&$\eta$&Surplus/$H$ exceeds\\\midrule
4.94&6.30&4&0.0863&0.0066\\
6.30&7.10&5&0.0556&0.0060\\
7.10&7.42&5&0.0829&0.0059\\
7.42&7.52&6&0.0243&0.0039\\
7.52&7.56&6&0.0256&0.0058\\
7.56&11.36&6&0.0278&0.0031\\
11.36&20&6&0.0301&0.5063\\\bottomrule
\end{tabular}
\end{table}

Finally take $100\le H\le65536$ and $k=5H-6\ge4.94H$. Reed and Wood \cite[Lemma 2.5]{RW} give, at
density $2k$, either a $K_k$ minor or a minor of order $N\le4k<20H$ and minimum degree at least
$\max(k,0.6518N)$. In each window of Table~\ref{tab:short} use the same uniform blocks, with
$p=\max(0.6518,4.94/U)$ and $q=1-p$. A disconnected block with no singleton component has at least
$2(b-2)$ separated pairs. A singleton supplies $b-1$ such pairs. Charging the remaining fraction to the
singleton count gives the disconnection bound
\[
 D=\frac{\binom b2}{2(b-2)}q(2q)^{b-2}
 +b\left(1-\frac{b-1}{2(b-2)}\right)q^{b-1}.
\]
Indeed the expected singleton count is at most $bq^{b-1}$, and the expected separated-pair count has the
common-neighbour bound used above. Here $b\le L$, $N/(N-b)\le100/99$, and $m/H\ge L/b-1/100$. The exact
lower bound on the surviving surplus divided by $H$ is
\[
 (L/b-1/100)\left[1-D-\eta-\frac{65536U}{2b}
 \left(\frac{100q^b}{99\eta}\right)^b\right]-1 .
\]
It is positive in all seven windows. This forces the desired minor at density $2k$ and hence gives
$\chp\le4k=20(H-1)-4$ under exclusion.
\end{proof}

\section{A common reserve for the boundary and the paths}\label{sec:reserve}
A path can be arbitrarily long, so reserving a colour for each of its vertices would defeat a linear
bound. We shall split the used vertices into a small set and a part that can be coloured greedily. The
same small set can absorb the difficult vertices of a prescribed separator. This is particularly helpful
online, where a fresh offer cannot be saved for a later round.

Write $P$ for the excluded order, $u=\log P$, $\omega=P^{.9}$, and $S_C,S_L,S_{\rm P}$ for the three small-graph
prices per $P$. For disjoint $A,T$, \eqref{eq:np} and the arithmetic--geometric mean inequality give
\begin{equation}\label{eq:inc}
 e(A,T)\ge(1+\eta)P|T|\ \Longrightarrow\ |T|\le f_\eta|A|,\qquad
 f_\eta=6400^2u/\eta^2+2/\eta .
\end{equation}
Also at most $\binom{|A|}{2}$ outside vertices have at least $P$ neighbours in $A$. Give each such vertex an
unused pair of neighbours; a failure yields a subdivision of $K_P$ using the pairs already assigned.

\begin{lemma}[Deleting a routed set]\label{lem:delete}
Suppose $\log P\ge606$. A set consists of a core $V_0$ of order at most $P^{7/5}$ and a remainder $Y'$ which in reverse peeling
order has fewer than $LP$ earlier neighbours, including the core, where $z(V_0)\le LP$. Suppose outside vertices
with at least $P$ neighbours in the core, and their neighbours in $Y'$, number at most $20P^4$. At other outside
vertices suppose direct conflicts with $V_0\cup Y'$ cost at most $LP$. For $1\le L\le91$ deleting the set costs
at most $LP+2\omega+2$.
\end{lemma}
\begin{proof}
Ordinary colouring uses separate palettes. For lists and painting let the suffix have price $s$ and set
$M=\ceil{s+LP+2\omega+1}$. Give each name, or each round after its marks, a common independent head with
probability $(LP+\omega)/M$. Serve $V_0$ on heads. Greedily serve $Y'$ in reverse peeling order, restricting the
neighbours of exceptional suffix vertices to heads. On $V_0$ and the restricted greedy vertices test that the
first $M$ offers contain at least $\ceil{LP}$ heads. At the exceptional suffix vertices test at most
$LP+2\omega+1$ heads and suppress those heads. Elsewhere discard only actual conflicts. A refusal in the greedy
order consumes a distinct earlier neighbour. The lower and upper shortfall probabilities are each below
$\exp(-P^{.8}/200)$ at the intakes used here, and $|V_0|\le P^{7/5}$ in each use. Test only the indicated number
of offers, padding stopped sequences with independent coins. Against a fixed winning Lister this gives a
positive-probability extension, a contradiction. For lists use coins per name fixed before choosing colours. The
same proof permits additional exceptional suffix vertices with polynomially many restricted neighbours.
\end{proof}

\paragraph{Templates.}
On an induced host $J$, a list or paint template at connectivity $k$ consists of priorities $S$ and
integers $0\le b(v)<k$ at the free vertices with
\begin{equation}\label{eq:budget}
 k|S|+\sum_{v\notin S}b(v)\le2k^2 .
\end{equation}
Offline the priorities have a proper prescription, and up to $b(v)$ names may be forbidden at $v$.
Online an oracle may fire an independent subset of the marked priorities in each round, each priority at
most once. It may also bar at most $b(v)$ free offers at $v$ in total. Its choices precede the response.
A success honours the prescriptions or firings and serves each free vertex within $N$ names or marks. A
failing template admits a list instance or an online adversary that prevents this. For the oracle game
the state consists of the painted free vertices, capped offer and ban counts, and fired priorities. A
forceable failure is forceable within a uniform finite horizon. Starting from already lost states, add
all states from which the adversary can force a move into the current losing set. This reaches a fixed
point on the finite state space. Thus all stopped random strategies below may be tested against a fixed
finite adversary.

\begin{theorem}[Two offer rates in a bounded game]\label{thm:joint}
Suppose $\log P\ge735$, $P\le k\le12P$, $1\le p\le2$, $P\le pn$ and $9\le x\le23$.
Let a selected host carry a failing list or paint template with connectivity budget $k$ and
integer input $N>6k$, where $|N-Tn|\le1$. Suppose
\[
 T>6k/n+.015,\qquad T-2.5k/n-.015>(x+.001)p.
\]
Let $F$ be one of the footprints specified below. If the enlarged core can be coloured at cost
at most $xP$, and each vertex in the greedy order has at most $xP-1$ earlier neighbours
including the core, the combined debit in units of $n$ is at most
\begin{equation}\label{eq:fused}
 1.023p+(x+.002)p\,\frac{T}{T-1.02p-.015}.
\end{equation}
The permitted footprints are the empty set, the two-family history of Section~\ref{sec:separate},
and the junction and paths of Section~\ref{sec:assembly}.
\end{theorem}
\begin{proof}
The boundary vertices with many bans need the highest service rate. Their neighbours are the only vertices at
which spending that rate could harm the residual game. Include both layers in the bounded set before choosing a
single strategy for its induced graph.

Order the free ban counts $b_i$ decreasingly and pad by zeros. Some $0\le j<k$ has $s+j+b_{j+1}\le5k/2$,
$s=|S|$, by the prefix averaging argument of Proposition~\ref{prop:prefix}. Serve $A=S\cup U_j$, with the first
$j$ free vertices greedy after $S$. Every such vertex succeeds since $N>6k$. Let $B$ consist of the remaining
vertices with more than $1.01P$ neighbours in $A$ or more than $.01P$ bans. Add $B$ and the extra layer $E$ of
vertices outside $A\cup B$ with more than $1.01P$ neighbours in $A\cup B$ to the bounded footprint. By
\eqref{eq:inc},
\[
 |B|\le f_{.01}|A|+200k^2/P,\qquad |E|\le f_{.01}(|A|+|B|).
\]
Remove these vertices from the sparse part, then peel. Write $V_0,Y',Z$ for the enlarged core, its greedy
remainder and the suffix; $Z$ is contained in $J-F$.

Feed \emph{all} eligible observations on $B$ to the strategy on $V_0$. Each vertex there has at least $N-5k/2$
such observations. On $V_0-B$ feed only common heads on eligible observations. Put
$D_0=\floor{N-1.02P}$ and use head probability $(xP+\omega)/D_0$, with $\omega=P^{.9}$.
The intake assumptions give $D_0\ge xP+\omega$ and $N/D_0\le2$.
Each vertex loses at most $1.02P$ observations to $A$ and its own bans. A single strategy
serves the marked subset of $V_0$, respecting the edges between $B$ and $V_0-B$.
For lists restrict the lists in the same way.

Exceptional suffix vertices have at least $P$ neighbours in $V_0$, or belong to the off-path exceptions of a
piece. Restrict their neighbours in $Y'$ to eligible heads; other greedy vertices can use all eligible marks. In
this order every refusal due to the core or to a greedy predecessor charges one of the $xP-1$ neighbours. An
exceptional suffix vertex suppresses all heads. Its other conflicts are with $A\cup B$ and its own bans, jointly
at most $1.02P$ because it lies outside $B\cup E$. Other suffix vertices have fewer than $P$ neighbours in $V_0$
and at most $6.03P$ in the sparse history, or $3.015P$ in a piece. Including the first-layer
loss gives at most $8.05P$ on the history and $5.035P$ on a piece. The sparse loss is zero
for the empty footprint. These losses all fit \eqref{eq:fused} because $x\ge9$.

Test the first $\floor{N-1.02P}$ eligible offers on the core outside $B$ and on the restricted greedy vertices.
At exceptional suffix vertices test all $N$ offers for the upper head count. Their means are at most
$2(xP+\omega)+2$ under the intake hypotheses used here. Revealing a coin after the marks and the firings
preserves the binomial tails on a predictable subsequence. There are polynomially many tests by \eqref{eq:inc},
the pair count and the off-path bounds below. Their failure probabilities are below $\exp(-P^{.8}/400)$ at the
stated sizes. The suffix loses at most $1.02P+(xP+\omega)N/\floor{N-1.02P}+\omega+2$ offers. As
$\omega/P<10^{-8}$, the rounding and the unit intake shift fit \eqref{eq:fused}. An extension on the suffix
would now extend the original template.
\end{proof}

\subsection{The cost of a small set}
Bounding the parameter of a small induced set is easier than extending its colouring in an arbitrary
host. The following function includes alternatives useful on different parts of a separator.
Distinguishing these ranges saves colours when many separator vertices carry few bans.

Let $Q_z(y,P)$ be an upper bound for the cost of colouring at most $y$ vertices, up to three tokens of
rounding. Use the minimum of
\begin{equation}\label{eq:private}
 y,\quad (y+P)/2,\quad \max(y/2,y/3+P),\quad
 2P(1+\log(y/(2P)))\ \ (y>2P).
\end{equation}
In ordinary colouring also include $(y+3P)/4$, and in list colouring include
$\max((y+3P)/4,(5y+3P)/12)$. The latter follows from BKT and the Noel--West--Wu--Zhu inequality
$\chl\le\max(\chi,\ceil{(|G|+\chi-1)/3})$ \cite[Theorem 1.3]{NWWZ}.

For the second bound in \eqref{eq:private}, a maximal matching in the complement leaves a clique of
order less than $P$, giving a partition into pairs and singletons. For the third bound remove
independent triples until the remaining graph has independence number at most two. Every such graph has
order at most $3h$. A disconnected example consists of at most two cliques. In a connected nonclique an
induced three-vertex path dominates, since its ends are independent. Contracting this path produces a
vertex complete to the remainder, and induction applies. For residual order $w\le3P$ the matching gives
at most $(w+P)/2$ parts. The total is at most $y/3+P$. Split parts until their number is at least
$\ceil{|V|/2}$ if needed. The complete multipartite supergraph has parts of size at most three and order
at most twice its number of parts, so it is paintable with that number by Kozik, Micek and Zhu
\cite{KMZ}.

For the logarithmic bound set $r=2P$ and assume $y>r$. After $\ceil{r\log(y/r)}$ missed ordinary
exposures a vertex graduates. When graduates are marked paint one of them. On other rounds sample an
independent set of the marks with marginals $1/r$ by Reed--Seymour. The probability that any fixed
vertex reaches and misses all the ordinary exposures is at most $r/y$, also for adaptive marks. Some
outcome has at most $r$ graduates, since their expected number is at most $r$. Their service interrupts
at most $r$ rounds on that outcome. A budget $\ceil{r\log(y/r)}+r+1$ is enough against a fixed
adversary.

To transfer these estimates to deletion in an arbitrary host when $y\le90P$, vertex priority suffices if
it gives the chosen bound. Otherwise the chosen price before rounding is at least $P$. Repeat the proof
of Lemma~\ref{lem:delete} with $V_0$ the set, $Y'=\varnothing$, and the set's token bound in place of
$LP$. There are only $y+\binom y2$ tests, the lower mean is at most $91P+\omega+3$ and the failure
probability is at most $\exp(-P^{0.8}/200)$ per test. Thus $Q_z(y,P)+0.001P$ bounds the additive loss.
Ordinary colouring uses disjoint palettes. For rational computations we may replace the logarithm by its
four upper tangents at $y/P=4,8,16,32$ and use the smallest of the four. Each tangent dominates $y$ when
$0\le y\le2P$.

\paragraph{Sharper prices for deletion.}
Write $c=\min(y,(y+3P)/4)$ and include the following candidates in $Q_z(y,P)$, each with the fixed integer
allowance above. Smaller colour classes and order on the remaining core make different estimates effective at
different values of $y/P$.

\emph{Ordinary.} For $6P\le y\le90P$ include
\[
\frac{9P}{4}+
 \sum_{j=5}^{47}\frac{\max(0,\min(2P,y-2(j-2)P))}{j}.
\]
Indeed the Kawarabayashi--Song bound \cite[Theorem 1.6]{KS} is $n\le(2\alpha-2)h$ for $\alpha\ge3$. To see
$n\le3h$ at $\alpha\le2$, observe that in a connected nonclique an induced three-vertex path dominates (a
nonneighbour of the whole path makes an independent triple with its ends), so remove it and combine its
contracted branch with a model in the remainder. A disconnected case has at most two clique components. Thus
order above $2(j-2)P$ forces a stable $j$-set when $j\ge5$. Remove one such set at a time and give it one
colour. At $6P$ or below use BKT. To account for crossing a strip endpoint, extend the strip potential to the
left with slope $1/4$, agreeing with $(y+3P)/4$. When $j$ vertices are removed from a strip of slope $1/j$, all
crossed lower strips have slope at least $1/j$. The potential drops by at least one at each removal. Also
include $11P/4+2P\log(y/(8P))$ for $y>8P$. After $\lceil2P\log(y/(8P))\rceil$ fractional offers, the expected
residual order is at most $8P$. Choose such an outcome and use BKT for the $11P/4$ finish.

\emph{List.} For $y>24P/5$, include
\[
P\left[(1+\delta)\left(2J\log\frac{y}{24P/5}+\frac94\right)+0.0001\right].
\]
Bin the names into early and completion lists. On each early name offer the relevant uncoloured vertices a
fractional draw. The conditional service probability at each eligible offer is $1/(2P)$ or, using blocks,
$1/((1+\delta)2P)$. The early log quota in the two-bin price makes expected residual order at most $24P/5$.
Choose an outcome whose residual order is at most its floor. Now BKT and the Noel--West--Wu--Zhu bound
\cite{NWWZ} $\chi_\ell\le\max(\chi,\lceil(n+\chi-1)/3\rceil)$ give at most $9P/4+1$ completion colours per list.
Indeed at $n=24P/5$ the two linear prices are $1.95P$ and $2.25P$. The $0.0001P$ slack permits adding $10^{-5}P$
to an arbitrarily short early quota near the cutoff and covers both bin ceilings. Binomial shortfalls then have
total probability below one. Once successful names are fixed the expected-order argument is conditional on that
fixed choice, so the good events do not need independent coupling. This is a uniform list-colouring theorem on
the set and may be used in protected erasure and prefix extraction too.

\emph{Paint.} For each integer $3\le m\le32$ include
\[
\max\left(c+\frac{y-c}{m},\;
       \frac{m^2-3m+4}{m^2-m+2}\,y\right).
\]
Start with a fixed proper colouring using $k\le c$ classes. Split a class of size $s$ into $\lceil
s/m\rceil\le1+(s-1)/m$ classes, so the number is at most $c+(y-c)/m$. Split further if necessary to meet the
ceiling of the second term. On these parts take the complete multipartite supergraph. If its maximum part size
is exactly $m'$, the order criterion of Chang--Chen--Guo--Huang \cite{CCGH} gives paintability with its number
of parts whenever that number is at least $(m'^2-3m'+4)y/(m'^2-m'+2)$. The ratio is nondecreasing for integer
$m'\ge2$. When $m'=1$ the graph is a clique. Thus our bound for $m$ covers the actual $m'\le m$, with one
ceiling. Crucially the partition is fixed before Lister plays. The minor exclusion is used to obtain the initial
colouring of the original graph. The order criterion applies directly to its complete multipartite supergraph.
Each new price increases with $y$. At $6P$ the strip sum agrees with BKT; at $8P$ the logarithmic price starts
at $11P/4$; at $24P/5$ the two-bin price starts above the old list minimum. Thus the running minimum is
nondecreasing, as required for the integral below. The homogeneous versions are also nondecreasing in $P$ at
fixed $y$: in each ordinary strip the intercept is nonnegative, and the logarithmic candidates are used only
above their cutoff. For the list logarithm the derivative at the cutoff is positive since $9/4>2J$.

\subsection{Handing the last record to a degeneracy order}\label{sec:cap}
Suppose a given order has at most $DP$ adjacent predecessors per vertex. For each $x=(19/20)^j$, $1\le j\le200$,
keep the certified record targets strictly above $x$ and end with a thinning stage at $x$ itself. The last
target needs \eqref{eq:cumulative} only. At the greedy handoff test every fixed predecessor set. With the
exceptional probability bounded by \eqref{eq:cumulative}, it has at most $(Dx+\epsilon/2)P$ permanent graduates.
A greedy suffix vertex on a refused offer can charge a distinct adjacent predecessor that ever graduated. Thus
its quota is at most $bP=(Dx+\epsilon)P$. Order all marked late vertices by the given order when serving them.
The predecessor that blocks a refusal is painted that round, regardless of which vertex graduated first.

Let $\bar r_i=r_i/P$ and $A_i$ be this prefix's log gaps. For ordinary or list colouring put $a=J\sum\bar
r_iA_i$. For painting in the early rounds, set the final drop to $\bar r_{\rm last}$, pool adjoining $A_i/(\bar
r_i-\bar r_{i+1})$ violations as in Section~\ref{sec:small}, and use the actual outward speeds. Its cost $a_{\rm
on}$ is $J\sum_i(\bar r_i-\bar r_{i+1})g_i\sum_i A_i/g_i$. Sufficient prices per $P$ are
\[
\begin{array}{ll}
 C:&a+b+\epsilon,\\
 L:&(1+\delta)(a+b)+\epsilon,\\
 \mathrm{Paint}:&(1+\delta)(\sqrt{a_{\rm on}}+\sqrt b)^2+\epsilon .
 \end{array} \tag{D}\label{eq:cap}
\]
Take the minimum over handoffs, the original small-order price plus $\epsilon$ and greedy $D+\epsilon$. It
suffices to prove any improving handoff at price below $24P$, since the direct small-order price is always
available. Thus in such a handoff both early and late quotas have bounded coefficients, for every $D\ge0$. In
absolute units the early cost is proportional to $P$ and the late cost is $xD_{\rm abs}+\epsilon P$, where
$D_{\rm abs}$ bounds the number of predecessors. Consequently all the candidates in \eqref{eq:cap}, including
the square-root expression, are increasing in $P$ at fixed $D_{\rm abs}$.

Offline use successive bins, fixing the list name partition before experiments. Online draw early versus late
after seeing the marks with early probability $\sqrt{a_{\rm on}}/(\sqrt{a_{\rm on}}+\sqrt b)$. On an early round
perform the nested experiment on early marks. On a late round use the greedy suffix. For a fixed vertex each of
its two consecutive windows of marks has a predictable start. Pad after completion or a stop with independent
coin flips. With the $1+\delta$ factor, the probability of an insufficient number of its required labels is
exponentially small in the quota. Conditional on an early label, \eqref{eq:cumulative} applies to the early
experiment, with capital frozen on late rounds. For the finite handoff list the final target exceeds $1/30000$
and each positive last log gap exceeds $10^{-7}$. The earlier finite stage gaps exceed $\log(1.001)$. The ranks
used here are at least $2(h/q)P$ and $q x_{\rm stage}\le0.34$, so for any certified target above $1/30000$ these
ranks exceed $10^{-4}P$. For example $2h/q\ge2/\sqrt q>0.019$ when $q<10200$. All nonzero early quotas exceed
$10^{-11}P$ and the greedy quota is at least $\epsilon P$. Their shortfall bounds, with at most $3u+2$ ceiling
errors per vertex, and the predecessor exception sum are less than $1/2$. A losing instance must then force an
illegal early record with the probability used in Section~\ref{sec:small}. This proves \eqref{eq:cap} against
adaptive marks.
\emph{Simultaneous late-first service at bounded maximum degree.} Suppose instead that $\Delta\le DP$, with
$2\le D\le200$. At $D=2$ use greedy. Set $x=2/D$. On every round greedily paint marked graduates first, then
offer the remaining early vertices with \emph{no painted late neighbour} to one rank-$2P$ fractional block.
Early vertices count only these eligible offers toward their quota. The eligible set is known before drawing the
block, so the proof of \eqref{eq:cumulative} still applies. Test the entire fixed neighbourhood of every vertex
against its graduate record. Outside the exceptions each has at most $(xD+\epsilon/2)P$ ever-graduated
neighbours. An early interruption and a late greedy refusal at the same vertex are both charged to a neighbour
painted on that round. These charges are distinct across its whole lifetime. Consequently its total number of
marks is at most the early eligible quota plus $(xD+\epsilon)P$, including a final successful offer. The
resulting upper price is
\[
2J\log(D/2)+2+2\epsilon .
\]
For $D=35,68$ it gives $7.724517$ and $9.052863$ respectively. A degeneracy order bounds only earlier
neighbours, whereas a late winner on an early interruption may be later in the order. For example the centre of
a star can have arbitrarily many such later neighbours. These maximum-degree prices have therefore not been
inserted in the degeneracy estimate.

\subsection{Extracting connectivity for lists and painting}
Any failing template at $N\ge4k$ leads to a $k$-connected induced subgraph carrying a failing
template at the same input. In particular $z>N$ supplies the empty failing template to start.
To prove the assertion suppose all templates on $k$-connected induced subgraphs are
serviceable. At order at most $k$ greedy priority suffices, even after bans. At a separation with
separator $Z$ of size less than $k$, let $V_2$ be the lighter interior for the weights in
\eqref{eq:budget}, of weight at most $k^2$. Put $A_2=S\cap V_2$. On the first side increase the ban on
each free separator vertex by the number of its neighbours in $A_2$, to suppress their prescribed
colours or firings. The increase totals at most $|Z||A_2|\le w(V_2)$. Promote each separator vertex
whose new bound reaches $k$ to priority at cost $k$. Such vertices can be served greedily subject to the
enlarged bans and the old firings, since fewer than $2k$ other first-side priorities and fewer than $2k$
enlarged bans can block one. Offline choose their colours before extending the first prescription.
Online implement their firings in the indicated priority order before calling the first-side strategy.

Both sides have smaller order. Serve the first side by induction, then prescribe its separator on the
second side along with $A_2$. These prescriptions are compatible. Their total weight with the remaining
bans is at most $k|Z|+w(V_2)\le2k^2$. Online these two calls occur in this order in each round, with the
first response supplying the separator firings on the second side. This extends any original template,
contradicting its failure. Also, a $k$-template remains admissible at any $K\ge k$, since
$K|S|+\sum b(v)\le 2kK\le2K^2$.

\begin{proposition}[Prefix extraction]\label{prop:prefix}
A $k$-connected leaf carrying failure at integer input $N\ge4k$ has parameter at least
$N+1-5k/2$. For
$N\ge(\sigma+2)k$, $\sigma\ge4$ and $P\le k\le12P$, it also has parameter at least
\[
 N+1-2k-\frac1k\int_0^k C(y)\,dy-3\omega-9,\qquad
 C(y)=\min\{y,\sigma Q_z(y,P)/(\sigma-1)\}.
\]
\end{proposition}
\begin{proof}
Write $s=|S|$, $\ell=2k-s$, and order free vertices by decreasing bans $b_1,b_2,\ldots$, padding by
zeros. For any nondecreasing prefix price $C$, some $0\le j<k$ has
\[
 b_{j+1}+C(j)\le \ell+k^{-1}\int_0^k C(y)\,dy .
\]
Otherwise summation and the left rectangle bound give $\sum b_i>k\ell$, contrary to \eqref{eq:budget}.
If necessary truncate $j$ to the number of free vertices. For $C(y)=y$, serve the prefix by priority
after $S$ and before the suffix. Fewer than $s+k+j\le4k$ obstructions affect any prefix vertex. The
suffix loses at most $s+j+b_{j+1}\le5k/2$ offers. If it could be served on the remaining offers the
template would extend. Counting the integer losses and the final failed extension gives the first assertion.

For the refined $C$, use the same procedure when $C(j)=j$. Otherwise set $U=N-s$. The prefix gets
eligible unbarred heads with probability $(Q_z(j,P)+3+\omega)/(U-k)$. Here $U\ge\sigma k$,
$Q_z(j,P)<j<k$ and the uses have $k\ge P$, so this probability is at most one. Each prefix vertex has
$U-k$ such observations available and needs at most $Q_z(j,P)+3$ heads. At each suffix vertex with at
least $P$ prefix neighbours, test only its first $U$ opportunities eligible with respect to the old
priorities, charging its own bans separately. Enough usable offers among this prefix of its observations
suffice. The mean head count is at most $(Q_z(j,P)+3+\omega)\sigma/(\sigma-1)$, giving upper allowance
$C(j)+3\omega+8$ with the same binomial tails as above. The other suffix vertices lose fewer than $P\le
C(j)$ prefix offers, since $C(j)<j$ requires $j>P$, and there every nongreedy price is at least $P$.
There are at most $k+\binom k2$ tests. At the intakes used here $Q_z(j,P)\le12P$, so the failure
probabilities are below $\exp(-P^{0.8}/200)$. The fixed-name construction is identical for lists. The
original priorities, prefix and suffix bans together give the displayed loss.
\end{proof}

\subsection{Ordinary colouring and the cost of repairing a boundary}
In ordinary colouring, a colour used at a prescribed vertex may also occur far from the separator.
Reserving a new name for every prescribed vertex wastes colours when their contractions have small
chromatic number. We group all conflicts at their first prescribed neighbour, contract the resulting
stars, and use the BKT bound on the resulting minor.

\begin{theorem}[Ordinary connectivity extraction]\label{thm:extract}
Let $k\ge1$, $r=\chi(G)$, $N=r-1$, $t\ge h(G)$, and $\ell=20000\ceil{\log_2(2k+2)}$. In any column of
the table, $N\ge Ak+\ell+2$ guarantees a $(k+1)$-connected induced subgraph of chromatic number at least
\[
 r-\ell-\ceil{(2k+3t)/4+ck}.
\]
\[
\begin{array}{c|rrrrrr}
 A&9/2&5&11/2&25/4&113/16&8\\ \hline
 c&1/4&1/8&1/16&1/28&0&0
\end{array}
\]
\end{theorem}
\begin{proof}
Use the ordinary minimal-template argument of Nguyen \cite{Ng}. An admissible prescription $f$ colours a
set $S$ properly from $[N]$ and forbids sets $F_v\subseteq[N]$ of size at most $k$ at free vertices,
with $k|S|+\sum |F_v|<2k^2$. Choose an induced $H$ of smallest order admitting a nonextendible
prescription, then maximise $s=|S|$. The empty prescription fails on $G$. More generally the same minimum may be
taken in any graph carrying a failing ordinary prescription at this input. Each $|F_v|$ is strictly less
than $k$. In case of equality, prescribing at $v$ a name outside $F_v$ and the prescribed names costs no
more and is possible since $s\le2k-2$, $N\ge3k-1$. A prescribed vertex has more than $k$ free
neighbours, since otherwise one could delete it and forbid its colour at those neighbours. A free vertex
has degree greater than $N-k$, by extending a colouring after its deletion. Some vertex is free, so
$|H|\ge k+2$.

If $X$ of size at most $k$ separates nonempty interiors $A,B$, take $B$ with smaller weight, less than
$k^2$. It contains a free vertex by the neighbour property. On the proper induced graph $A\cup
X\cup(B\cap S)$ extend the restricted prescription by minimality. On the other proper induced graph
$B\cup X$ prescribe the resulting colours on $X$ as well as the old colours on $B\cap S$. They are
compatible and the weight is at most $k|X|+w(B)<2k^2$. Extend and glue, contradicting failure. Thus $H$
is $(k+1)$-connected.

Put $d=2k-s$, $z_0=d/k$, $y=A-2+z_0$, $b=\min(s,\floor{(s+3t)/4})$ and $w=\ell+\ceil{d/4+ck}$. Choose
$w$ reserve colours $Q$ uniformly outside the prescribed names. The proportion of a forbidden set among
eligible names is at most $1/y$. Hoeffding's inequality gives probability at most $e^{-w/5000}$ that a
given forbidden set meets $Q$ in more than $(1/y+0.01)w$ names. Fewer than $2k^2$ sets need testing, so
a successful $Q$ exists. In the $25/4$ column we can strengthen this bound to $2w/7$ because the
eligible proportion is at most $4/17$, with $4/17+0.01<2/7$. At $A=8$ we use the weaker bound
$w/3$.

Suppose $\chi(H-S)\le N-w-b$. Choose a uniform $b$-set of secondary names outside $Q$ and the
prescription. There is room since $N-w-s\ge k(y-z_0/4-c)\ge2k$. Inject the classes of a fixed colouring
of $H-S$ uniformly into the primary names outside $Q$ and the secondary set. Assign each vertex
conflicting with the boundary to its first conflicting prescribed neighbour in a fixed order. The
vertices assigned to a centre have its primary colour and form an independent set. Contract the disjoint
stars in the graph on the centres and assigned vertices (including unused centres as singletons). The
quotient is a minor on $s$ vertices, so BKT gives a proper colouring with $b$ abstract names. Choose it
by a fixed rule depending only on the ordered quotient. Inject its used names uniformly into the
secondary set and recolour the assigned vertices by their stars. The centres retain their prescriptions.
Edges within a star, between stars and to unchanged vertices are all properly coloured. If $s=0$ the
primary colouring already gives a proper colouring before the ban repair.

The law of each free vertex's final colour is invariant under permutations outside $Q$ and the
prescribed names. Any one such colour has probability at most $1/(N-w-|f(S)|)$, where $f(S)$ is the set
of names prescribed. A prescribed name can occur only via the primary injection, with probability at
most $1/(N-w-b)$. Thus the expected number of forbidden violations is less than $kd/(N-w-s)$. There are
at least $w(0.99-1/y)$ allowed reserve names at each offender. For $A=9/2,5,11/2,113/16$ the comparison
needed is
\[
 (0.99y-1)(z_0/4+c)(y-z_0/4-c)-z_0y\ge0,\qquad 0\le z_0\le2.
\]
Here is a finite rational certificate. On the 32 intervals $[i/16,(i+1)/16]$ evaluate the cubic at the
four equally spaced points to get $v_0,\ldots,v_3$. Its Bernstein coefficients are
$v_0,(2L_1-L_2)/18,(2L_2-L_1)/18,v_3$, with $L_1=27v_1-8v_0-v_3$ and $L_2=27v_2-v_0-8v_3$. The
respective minima, over all intervals and coefficients, are
\[
 284243/1638400,\qquad 6683/393216,\qquad 36019/4915200,\qquad 0 .
\]
The Bernstein basis is nonnegative and sums to one. At $A=25/4$, $c=1/28$, the corresponding comparison
with $5w/7$ allowed names follows from
\[
 \frac57(z_0/4+c)(17/4-c+3z_0/4)-z_0
 =\frac{15z_0^2}{112}-\frac{179z_0}{784}+\frac{295}{2744}
 \ge\frac{3359}{329280}.
\]
At $A=8$ the denominator $N-w-s$ is at least $6k$, so at most $d/6\le2w/3$ offenders are needed. In
every column some outcome has at most the number of allowed reserve names at each offender. Greedily
assigning distinct allowed names to them extends the prescription. This contradiction gives
$\chi(H)\ge\chi(H-S)\ge r-w-b$. Now $b+\ceil{d/4+ck}\le\ceil{(2k+3t)/4+ck}$, as required.
\end{proof}
Only the repair uses the bound $t$ on Hadwiger number. In particular one can first select the connected
nonextendible $H$, then use $t=h(H)$ even when $G$ has a larger clique minor. The zero-extra-loss row at
$k=4h(G)$ has leading intake $28.25h(G)$ and leading loss $11h(G)/4$.

\subsection{Carrying a prescription across erased vertices}\label{sec:transfer}
An overlap can contain some, but not all, members of a prescribed colour class. The remaining members must still
be recognisable when the colouring is lifted.

\begin{lemma}\label{lem:unit}
Let an ordinary $k$-template fail on a palette of $M>|U|+4k+1$ colours. On deleting any $U$ a $k$-template fails
with $M-|U|$ colours.
\end{lemma}
\begin{proof}
Colour $U-S$ greedily with distinct names avoiding all prescribed names and each vertex's own forbidden names.
Include these names and $f(U\cap S)$ in a set $D$ of exactly $|U|$ names, padding from outside $f(S)$. For each
surviving prescribed class whose name lies in $D$, choose its own temporary name outside $D\cup f(S)$. There is
room for these choices since $|S|<2k$. Rename those prescribed classes, remove $D$ from the palette, and
intersect the free ban sets with the remaining palette. The prescription is proper and its weight cannot
increase. Given an extension, restore the names of the renamed prescribed vertices. No free vertex in the suffix
uses a name in $D$, the old prescription was proper, and the greedy colours on $U-S$ avoided all old prescribed
names. This would extend the original template.
\end{proof}
For lists and painting the same unit price holds at $M>|U|+3k+1$. Give the priorities in $U$ and the other
deleted vertices their prescribed or greedy serves before responding on the remainder, blocking at most $|U|$
observations there. In lists choose the free names on $U$ distinct and outside all old priority names, obeying
their bans. Residual lists omit conflicts with $U$, and the surviving priorities keep their prescribed names.
Online filter the marks at each surviving free vertex whenever a deleted neighbour fires or is painted. Keep
surviving priority firings under the oracle, and filter greedy service in $U$ against those firings and the old
bans. Each deleted free vertex loses at most $|U|-1+3k$ rounds. The original bans at the surviving free vertices
can be passed through only on unfiltered observations. A winning response on the remainder at $M-|U|$ would
therefore win the original finite game. This is a transfer of failure through an arbitrary erased set.

\subsection{One ordinary palette for stars and a routed set}\label{sec:stars}
The secondary colours in ordinary boundary repair can do more than recolour the conflicting leaves.
Leaving the routed set in the minor when contracting the stars makes every leaf--footprint conflict
visible in the same colouring problem.

Fix the ordinary minimal failing host just constructed, its prescription on $S$, $s=|S|$, and
the palette $[N]$. Let $F$ be a set to delete. Fix a colouring of $H-(F\cup S)$.
Choose $w$ reserve names $Q$ uniformly outside the prescribed names. With positive probability
each forbidden set meets $Q$ in at most $(k/(N-s)+.01)w$ names, by Hoeffding and a union bound
over at most $2k^2$ sets. In our applications $w\ge .001n$ and this exceeds
$20000\log_2(24n+2)$. Next choose $L$ secondary names uniformly outside $Q$ and the prescribed
names. If $\chi(H-F)\le N-w-L$, inject the fixed colouring classes uniformly into the other
$N-w-L$ primary names. These may include prescribed names.

Assign each free vertex conflicting with a prescribed neighbour to the first such neighbour.
This takes leaves only from the fixed colouring, outside $F$. In the induced graph on the leaves,
$S$ and $F\setminus S$, contract the disjoint stars, including unused centres as singletons.
The remaining vertices are $F\setminus S$ and at most $s$ centres, with every new edge incident to a centre.
Suppose every such minor is $L$-colourable. Choose an abstract proper colouring by a rule depending
only on its ordered vertices and edges, then inject its used classes uniformly into the secondary
names. Assign the secondary colours to the footprint vertices and to the leaves of their stars.
Keep the original prescriptions at the centres. The leaves of one star were independent in the
primary colouring. All inter-star and leaf--footprint edges occur in the quotient. All other
possible conflicts are prevented by disjoint palettes or by the original primary colouring.

At a free vertex every name outside $Q$ and the prescribed names has probability at most
$1/(N-w-s)$ by permutation symmetry. A specified prescribed name can occur only in the original
primary injection and has probability at most $1/(N-w-L)$. The expected number of violated bans
is therefore at most $k(2k-s)/(N-w-\max(s,L))$. If this is at most
$w(.99-k/(N-s))$, some outcome allows every offender its own allowed reserve name. This contradicts
failure, giving the desired lower bound on $\chi(H-F)$. The failing leaf was chosen before $F$.

We now measure all sizes in units of the parent label count $n$. For an intake $T$ and a given
type of footprint, let $L(h)$ be an upper bound on the quotient price when $s\le h$.
Set $T'=T-.004$ and partition $[0,2k]$ into 96 closed intervals $[l,h]$ of length $k/48$.
For each interval put
\[
 L=L(h),\quad a=.99-k/(T'-h),\quad D=T'-\max(h,L)-.001,\quad C=k(2k-l)/a .
\]
When $a,D,D^2-4C$ are positive, take
\[
 w=\frac{2C}{D+\floor{10^8\sqrt{D^2-4C}}/10^8}+.001 .
\]
Require $w(D-w)>C$ and $T'-h-w>L+.001$ on all 96 intervals. Then
\begin{equation}\label{eq:delta}
 \Delta(k,p,T;F)=\max_{[l,h]}(L+w+.002)
\end{equation}
bounds the combined loss per $n$. Here $p$ is the excluded order per $n$ used in $L$.
Indeed the tests use the worst numerator and denominators on each interval. Taking integer
ceilings of the palettes and selecting a failing leaf at one less than integral input fits the
displayed allowances. At any higher input the same absolute reserves suffice. The quotient
prices for \eqref{eq:delta} will follow from the order and degeneracy estimates for the actual
footprints in Sections~\ref{sec:separate} and~\ref{sec:assembly}.

\section{Disjoint pieces from partial clique models}\label{sec:separate}
A large-colour graph may supply a new highly connected piece that overlaps a previously chosen one. A
large overlap lets us extend a partial clique model. A small overlap can ultimately be erased. The
number of extensions is enormous, but at each instant there are few active paths. We bound the cost of
this active union independently of the lengths of its paths.

\subsection{A compact region for repeated routing}
Call a subgraph a \emph{district} for $P$ if, for any $p\le P$ disjoint prescribed pairs of distinct
terminals, it can join those pairs by disjoint paths while exhibiting a clique model at any specified
subset of at most $s_P$ first ends. Each branch meets the union of the paths just at its own designated
end. The capacity is the largest number of first ends allowed in this prescription.

A district must route arbitrary pairs and also supply prescribed clique adjacencies at a few first
ends. A sample of fixed order can be much too sparse for the second task. Sampling a fraction of a
localised core gives enough edges, provided the complement retains its connectivity.
\begin{lemma}[District]\label{lem:district}
For $u=\log P\ge735$, a $K_P$-minor-free graph with $z>13.1P+2$ contains a district on at most
$10^{91}Pu^3$ vertices with capacity $s_P=\floor{P/(5000\sqrt u)}$.
\end{lemma}
\begin{proof}
Pass to minimum degree at least $z-1$ and apply the $.9915$ form of Theorem~\ref{thm:local}.
The retained density exceeds $.9915(13.1)P/2>6.49P$. Lemma~\ref{lem:core} with
$k=\ceil{2.10P}\le2.11P$ gives a $k$-connected core $J$ of minimum degree greater than
$6.49P$ and density greater than $5.12P$. Fix $p'\le P$ prescribed pairs and designate $s\le s_P$
of their first ends. Include each vertex other than the $2p'$ ends in $X$ independently with
probability $.005$.

At every vertex test a lower fraction $.0035$ on its eligible neighbours and an upper fraction $.008$
on its full neighbourhood. Test the same upper fraction on one fixed $k$-neighbour set per vertex
and on each cut certificate described below. Every eligible neighbourhood has size $>4.49P$.
On a set of size $m$ the lower-tail exponent per vertex is at least
$.0015^2/(2\cdot.005)$ and the upper-tail exponent at least $.003^2/[2(.005+.003/3)]$.
Both exceed $1/10000$. Ineligible vertices only improve the upper tests.

A cut of size less than $\floor{.98k}$ in $J-X$ would leave each interior vertex more than $.01k$
neighbours in its own interior. For $N=|J|$, each interior is open-dominated by some sequence of
$L=\ceil{200(N/k)\log(2N)}$ of its vertices, since uniform draws miss any one neighbourhood with
probability at most $\exp(-.01kL/N)$. For each possible pair of samples whose full neighbourhood
unions have order at least $k$, fix $k$ disjoint cut objects as in Section~\ref{sec:small}.
The support has order between $k$ and $2k$. At most $.016k$ of it is sampled, and the cut supplies
fewer than $.98k$ further hits. This cannot hit every object. The fixed-neighbour tests also leave
more than $.98k$ vertices. All tests succeed simultaneously since $\log(2N)<2u$ and
\[
 4(L+1)\log(2N)<10^{96}u^5<P/10^5 .
\]
The left side bounds the logarithm of the number of tests. The last comparison holds at $735$
and its exponential-to-polynomial ratio increases.

Every vertex has more than $.0035(4.49P)$ sampled neighbours, so $J[X]$ is nonempty and has
density greater than $30P/5000\ge30s\sqrt{\log s}$ for $s\ge2$. It contains a $K_s$ minor by
\eqref{eq:kost}. Use the empty model or a singleton if $s\le1$. Summing the full-neighbourhood
upper tests over all vertices bounds the sum of the degrees in $X$ by $.016e(J)$. Thus
$\dens(J-X)\ge .984\dens(J)>5(p'+s)$ and $\kappa(J-X)\ge\floor{.98k}>2(p'+s)$.
At a representative of each branch and at each designated end choose distinct fresh neighbours
outside $X$ and all ends, possible since $2P+2s<.992(6.49P)$. Thomas--Wollan
\cite[Corollary 1.2]{TW} links the $p'$ prescribed pairs and the $s$ pairs of fresh neighbours in
$J-X$. Attach each extra path to its branch and designated end. The branches meet the original
paths precisely at the designated ends.
\end{proof}

\subsection{Shortest path systems and their neighbours}
Two different minimum problems arise. Initially all paths start at the current tips. After a new piece
appears, some paths may have to be rerouted through the old ones, whose vertices have already been paid
for. A minimum-cost augmentation lets us bound the edges on the newly paid vertices using only the
number of new starts.

\begin{lemma}\label{lem:path}
For a family of $b$ disjoint paths in a $K_P$-minor-free graph, at most $3\cdot10^{16}u b$ vertices have
neighbours on at least $1.005P$ distinct paths other than their own, if any.
\end{lemma}
\begin{proof}
Independently select paths with probability $999/1000$ and contract the selected ones. A vertex on a
path is retained as a singleton with probability at least $1/1000$. Conditional on retention, among
$a\ge1.005P$ neighbouring paths the probability of having fewer than $1.002P$ selected is at most
$(a/1000)/(a-1.002P)<1/2$ by Markov's inequality. For a vertex off the paths, retention is automatic and the
same bound applies. By
\eqref{eq:inc} the number of retained singletons with this many neighbours among the representatives is
at most $f_{0.002} b$. Taking expectations proves the claim since $2000 f_{0.002}<3\cdot10^{16}u$.
\end{proof}

\paragraph{The first system.}
Join $p$ distinct tips $W$ to a target set $T$ by disjoint paths of minimum total length, meeting
endpoint sets only at their ends. A vertex outside the paths and endpoints has at most three neighbours
on any path, by a shortcut. When $T$ has unused vertices, they too can be ignored in interior edge
counts. For every subset of internal path vertices the induced density is at most $(3p-1)/2$. To prove
it, split each vertex into an arc $v^-v^+$ of unit capacity and unit cost and use graph arcs $v^+w^-$ of
cost zero and capacity greater than the flow value. Source and sink enforce the distinct starts and free
target ends. A minimum integral flow has no negative residual cycle. Remove cycles from its support.
Shortest distances $\pi$ in the residual graph from a zero-cost supersource satisfy $\pi(y)-\pi(x)\le
c(xy)$ on each residual arc.

A used vertex gives an interval $[\pi(v^-),\pi(v^+)]$ of length at least one by its reverse arc.
Consecutive intervals on a path have a common endpoint because the connecting graph arc is residual in
both directions. Intervals of adjacent internal vertices intersect by the two forward graph arcs. Group
equal left endpoints. At a group of $s\le p$ intervals, each has at most $p$ neighbours with strictly
earlier left endpoint, one per path at that level. At most $\binom{s}{2}$ edges lie inside the group.
This gives the claimed density on every subset. Alternatively charge each edge to its later left
endpoint, breaking ties arbitrarily. Each path has at most two intervals containing that point. After
deleting the high-incidence vertices of Lemma~\ref{lem:path} the hereditary density is at most $2.01P+2$
(including the vertex's own path). The argument applies after trimming starts, with all original ends
put in the exceptional set.

\begin{lemma}[Adding free starts]\label{lem:augment}
Let $W,C,T$ be disjoint, $|W|=z_0$. Suppose the ambient graph contains $z_0$ disjoint $W$-to-$T$ paths
avoiding $C$. Suppose also that a $(z_0+a)$-connected subgraph contains $W$, at least $z_0+a$ vertices
of $T$, and at least $a$ vertices of $C$. There are disjoint paths to $T$ from all of $W$ and $a$
distinct vertices in $C$, with interiors avoiding $W,C,T$.
\end{lemma}
\begin{proof}
Use split vertices of unit capacity, unit source arcs to $W$ and a capacity-$a$ arc from the source to a
gate feeding $C$. Omit graph arcs into $W\cup C$ and out of $T$, with all remaining nonvertex capacities
larger than $z_0+a$. Truncate the saved paths at first target entry. A cut of capacity less than $z_0+a$
cannot cut the gate supply, as it must also hit all saved paths. Let $D$ be its cut vertices and $W_0$
the starts whose source arcs it cuts. If $D$ covers all $C$ in the witness it pays for at least $a$
extra vertices outside the saved paths. Otherwise the connected witness minus $D\cup W_0$ joins a
surviving vertex of $C$ to a surviving target. Truncate at its first target and start at its last $C\cup
W$ vertex. This suffix is accessible through the gate or an uncut source arc and avoids the cut.
Integral max flow gives the paths.
\end{proof}

\paragraph{The augmented system.}
Use $z_0=a=p$. Let $\mathcal Q$ be the saved first system, $K=T\cup V(\mathcal Q)$, disjoint from $C$.
Minimise the number of charged vertices $U=V(\mathcal P)\setminus K$ in a mixed system $\mathcal P$. A
vertex outside $K\cup C\cup V(\mathcal P)$ has at most three neighbours in $U$ per path, since four
allow a shortcut replacing at least two charged internal vertices by one. We need two further properties
of a minimiser:
\begin{equation}\label{eq:mixed}
 \begin{split}
 e(D)&\le(3p-1)|D|/2\qquad(D\subseteq U\setminus C),\\
 N(C\setminus V(\mathcal P))\cap(U\setminus C)&\subseteq E_{\mathcal P},
 \qquad |E_{\mathcal P}|\le p .
 \end{split}
\end{equation}
Use vertex costs zero on $K$, one elsewhere, fixed supplies at $W$ and $p$ extra units supplied at the
gate. Use capacity $4p+1$ on the allowed graph and gate-to-start arcs. Augment from the gate to the sink
in the residual network of the saved flow. Its arc costs are nonnegative since all saved arcs cost zero.
Subtracting the saved flow from any mixed flow gives a feasible augmentation of the same cost after
cancellation, and conversely. Choose a minimum-cost integral augmentation, remove its cycles and
decompose it into $p$ gate paths. On combining with the saved flow cancel final cycles, all of zero cost
by minimality. Each charged vertex lies on exactly one gate path.

Use residual distances for the augmentation \emph{in the residual network of the saved flow}. Potentials
are nondecreasing along its used arcs, by their reverse-arc inequalities and their nonnegative original
costs. Charged intervals have length at least one, with disjoint interiors along a gate path. Between
adjacent charged vertices outside $C$ the graph arcs remain forward-residual by their large capacities.
The equal-left-endpoint argument now counts only $p$ paths and proves the first line of
\eqref{eq:mixed}. An augmented path starts with a vertex $c_i\in C$ whose input potential equals that of
the gate, since the used gate arc remains residual in both directions. Its output potential exceeds this
by at least one. There is no later visit to $C$, since arcs into $C$ were omitted and the saved flow
avoided $C$. For unused $c\in C$ its unused gate and vertex arcs give output potential at most the gate
potential plus one. A charged neighbour outside $C$ therefore has input potential at most that value. On
its gate path it can only be the first charged vertex after $c_i$. Collecting at most one per path gives
the second line.

\subsection{The lexicographic construction and its deletion cost}
Let $p=P$ and let $q$ be the desired number of pieces, an integer at most $91$ in the application.
Divide the $p$ labels into $g=\ceil{10002\sqrt u}$ balanced nonempty groups. Schedule
each group and each union of two groups once. All pairs of labels are covered and no scheduled set has
size greater than $s_P$, since $P/(5000\sqrt u)-2P/(10002\sqrt u)>3$. Let $N_0$ be the actual number of rounds,
at most $10^8u$. A partial
construction, called a slot, has $p$ disjoint labelled branches ending at distinct tips $W$ in a
$2p$-connected induced carrier $J$. Its saved vertex set $F$ contains all its branches and meets $J$
just at its tips. Initially the tips are singletons in the carrier. Each round adds the adjacencies for
the next scheduled set.

In the ambient graph with the earlier slots' saved sets removed, choose a district $T\subset J-W$. We
justify its intake below. In this ambient minus $F\setminus W$, find a minimum first system $\mathcal Q$
from $W$ to $T$, which exists by Menger inside $J$. Save $F^-=F\cup T\cup V(\mathcal Q)$. A new carrier
$C$ off $F^-$ with $|C\cap J|\ge p$ allows the round to finish. Apply Lemma~\ref{lem:augment} in the
same ambient with old forbidden set $F\setminus W$, using $J$ as witness, and select the minimiser
\eqref{eq:mixed}. Match its $p$ new starts to the old tips in any bijection. For each label join its two
ends in $T$ and install the clique model on the scheduled first ends by Lemma~\ref{lem:district}. Append
the paths, their district connection, and the installed branch when present to its old branch.
Disjointness holds across labels and no old branch is met except at its tip. Save $F^+=F^-\cup
V(\mathcal P)$. This includes the entire district and meets $C$ precisely at the new tips. Carrier $C$
can now serve in the next round. Finishing a slot gives a $K_p$ minor.

Freeze all live slots with their pending first systems. Delete the active union and find a $2p$-connected probe
$C$ in the complement. For each live carrier, consider paths from $C$ to its surviving vertices in the graph
with the older histories and its own pending history removed. If there are $p$ disjoint such paths, advance the
earliest eligible slot and discard all younger slots. Otherwise append the probe as a new carrier.

Here is the cut argument for this stronger advance rule. In the augmentation network the $p$ saved paths must be
cut. A cut of capacity below $2p$ cannot also cut the gate supply of $p$. The $p$ probe paths avoid the saved
paths. Cutting all of them would cost another $p$ vertices. On a surviving path reach the old carrier, then
continue inside it after deleting the cut vertices and starts whose supply arcs were cut. Fewer than $2p$
vertices were deleted, so some district target is reachable. Truncate from the last available start to the first
target (or truncate first at a target reached earlier). The resulting path bypasses the cut. The minimum-cost
augmentation and the gate exceptions apply as before. Each new history meets the probe only at its tips.

A live slot after $i$ completed rounds has digit $i+1$ in base $N_0+1$, with empty slots represented by zero.
Advancing increases one digit and clears younger slots; appending fills the first empty slot. Completion
supplies $K_P$. In its absence this finite procedure reaches $q$ carriers, for any chosen $q\le91$. There are at
most $qN_0$ active districts, independently of the number of states visited.

\paragraph{The active union.}
Concatenate the active rounds by slot and time and trim the start from each first or mixed path. The
first paths form a disjoint family, as do the mixed paths. Within a completed round the two systems may
overlap, but future rounds miss its saved set except at their starts. Across active slots their saved
sets are disjoint. Put all districts, tips, path ends and sets $E_{\mathcal P}$ in $X$. Include also the
exceptional vertices given by Lemma~\ref{lem:path} for each trimmed family, even those off the active
union. There are at most $qN_0$ districts, $q(8N_0+3)P$ tips, ends and exceptional first charged
vertices, and $q(3N_0+1)P$ paths. Including the live priority sets for the protected search, we have
\begin{equation}\label{eq:snapshot}
 |X|\le91P\big[N_0\,10^{91}u^3+8N_0+7+(3N_0+1)3\cdot10^{16}u\big],
 \qquad N_0\le10^8u .
\end{equation}
Put the remaining active vertices in $Y$, assigning each its first entry phase (first system or mixed
augmentation). Within a phase order newly charged vertices by the left endpoint of their potential interval,
breaking ties consistently. On each final path the graph arcs have equal endpoint potentials and used vertex
arcs have nonnegative rise; a charged vertex has rise at least one. This follows by taking a feasible residual
potential for the final minimum-cost flow. Intervals of adjacent internal vertices meet. A current path
therefore contributes at most two earlier neighbours at a given left endpoint. An older path contributes at most
three charged neighbours by shortcutting. At an unused carrier vertex the second part of \eqref{eq:mixed}
removes the possible first charged exceptions. All original ends lie in $X$. On its own path the only possible
charged neighbours of a vertex are its consecutive charged neighbours, by shortcutting. Thus the same bound on
the number of incident paths covers both older and current paths in one family.

In one family there are at most $3.015P+2$ earlier neighbours per vertex, since fewer than $1.005P$ paths apart
from its own can contribute. In the union the bound is $6.03P+4$. Charging an edge at its later vertex gives the
same respective upper bounds on every induced density. Exterior vertices have at most $6.03P$ sparse neighbours.
For the union peel below $13.081P$ counting the fixed bounded set $X$ and the remaining vertices. A stalled
union of order $v$ sends at least $[13.081P-2(6.03P+4)]v>1.02Pv$ edges into $X$, and \eqref{eq:inc} bounds its
order. Thus the bounded core and greedy order cost at most $xP$ with $x=\max(13.085,S_z+.001)$ in list and paint
modes. For ordinary colouring perform the same operation on the first family at $7.051P$, since
$7.051P-2(3.015P+2)>1.02P$. Colour the other family greedily on a disjoint palette with $3.017P$ colours.
Together the price is $\max(7.052,S_C)+3.017<12.050$ at the main cutoff. These arguments still apply after
adjoining the bounded boundary layers or centres of contracted stars, since edges between sparse vertices are
unchanged.

\paragraph{Owning the overlap.}
For a subfamily $I$ let $D(I)=\sum_v(m_I(v)-1)_+$, where $m_I(v)$ counts its containing carriers. At the first
index in $I$, every later carrier avoided the earlier histories and this slot's pending history at its birth.
The failed advance towards the first carrier from any chosen later carrier gives a separator of size at most
$P-1$ in that ambient graph. The surviving first carrier lies on the specified shore. Every later carrier lies
on one shore together with the separator, by $2P$-connectivity, and meets no deleted history. Partition the
subfamily along the cut, with the two chosen indices on opposite sides. Across it common vertices lie in the
separator, even if the first carrier lost vertices in forming the ambient graph. Hence induction on $|I|$ gives
\[
 D(I)\le(|I|-1)(P-1),\qquad b_0=\ceil{(q-1)(P-1)/q}<P .
\]
If the first carrier has no surviving vertex outside the separator the same split puts it alone. Demand
$\max(0,|C_i|-b_0)$ distinct vertices for carrier $i$ from unit supplies at the vertices. For positive demands
the difference between the sum of orders of any subfamily and its union is precisely $D(I)\le |I|b_0$. These are
Hall's inequalities. An integral assignment leaves each carrier at most $b_0$ vertices to erase. Use
Lemma~\ref{lem:unit} and its list and paint counterparts before selecting the final connected piece. The
$2P$-template remains admissible for any larger connectivity parameter: $2k^2-k|S|$ increases there.

\section{Assembling and rooting the clique model}\label{sec:assembly}
Postle and Wood use permanent marks to preserve adjacencies when revisiting a piece
\cite[Section 10.3]{PWood}. Routing all labels once would give connected sets, but it need
not preserve the adjacencies built in an earlier piece. We place a permanent mark in each local
branch as soon as it has supplied its
adjacencies. When a later piece is processed, only components carrying a surviving mark must be
reattached. This makes the number of required terminals depend on the incidence design, independently of
the shapes of the branches.

\subsection{Replacement inside one piece}
Let $Q_1,\ldots,Q_q$ be disjoint induced pieces of order greater than $m$ in an $m$-connected
host. Give piece $Q_j$ a set $A_j\subseteq[n]$ of labels so that each pair of labels occurs
together. Put $\varepsilon=1$ in a rooted call and $\varepsilon=0$ otherwise. The capacities are
\[
 r_i=|\{j:i\in A_j\}|+\varepsilon,\qquad m=\sum_{i=1}^n r_i,\qquad t=m/n.
\]
Mark one vertex of $Q_j$ for each $i\in A_j$, using distinct vertices and avoiding all roots.
In a rooted call mark the prescribed root of each label as well. All our designs have $r_i\ge2$.
Localise a junction by Theorem~\ref{thm:local}. At density $4.0701m$,
Theorem~\ref{thm:knit} takes $m$ terminals with maximum part size $\max_i r_i$.
Alternatively, take $j_0=m-n+1$ pairs in Lemma~\ref{lem:linked}. A part of current size
$s_i\ge2$ spends $s_i-1\le r_i-1$ pairs. Each singleton spends half a pair before rounding
in Lemma~\ref{lem:knit}, and an absent part spends none. The sum before rounding is at most
$\sum_i(r_i-1)=m-n$, and $2j_0\ge m$. Thus this same linkage serves every later partition
within the capacities. Use the cheaper of the two densities. Menger paths from the initial
marks to the junction, followed by a realisation there, give disjoint connected sets for the labels.

Fix a piece $Q=Q_j$ and write $A=A_j$, $a=|A|$. Its task is to join disjoint groups of ports
$Z_i\subseteq Q$, making the groups indexed by $A$ pairwise adjacent. The required bounds are
\[
 |Z_i|\le r_i-\mathbf1_{\{i\in A\}},\qquad \sum_i|Z_i|\le m-a.
\]
Here and below empty groups can be omitted. To obtain these groups, remove the old occurrence
mark in $Q$ from each designated label. For every old label set meeting $Q$, keep its surviving
marks inside $Q$ and each outside component containing a surviving mark. Such a component
touches $Q$ along an edge of the old label set. Choose one endpoint in $Q$ as its port.
Together with the inside marks these ports form $Z_i$, with repeated vertices counted once.
Charge the chosen ports to one mark from each of the respective outside components. These charges
are distinct from each other and from the charges for inside marks, even if marks at a vertex
are counted with multiplicity. This gives the asserted individual and total bounds.
Each designated group is nonempty because its old set meets $Q$ and $r_i-1\ge1$ marks survive.
Leave untouched every nondesignated label set disjoint from $Q$.

Join these groups in $Q$, reattach the retained components and put a permanent mark in each
new designated branch. All vertices used by different labels are disjoint. Every branch
constructed in an earlier piece lies wholly in one retained outside component, witnessed by its
permanent mark. Its adjacencies therefore survive all subsequent replacements. Once every
piece has been treated, every pair of labels is adjacent.

The terminal count includes labels whose only remaining task in the piece is to stay connected.
For example, in a chain of three completely joined consecutive cliques, all paths from the first
clique to the third use the middle clique, however large the latter may be. Distinct exterior
components of one label can demand distinct ports when their attachment sets in a central clique
are disjoint. Figure~\ref{fig:ports} shows the two charges in one such replacement.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \draw[rounded corners=3pt,dashed] (-2.65,-.68) rectangle (2.65,1.02);
 \node[anchor=north west] at (-2.6,.99) {piece $Q$};
 \draw[thick] (-4.32,0)--(-1.9,0)--(0,0)--(1.9,0)--(4.32,0);
 \draw[thick] (0,0)--(0,.62);
 \fill (-4.32,0) circle (2.2pt); \fill (4.32,0) circle (2.2pt);
 \draw[fill=white,thick] (-1.9,0) circle (2.5pt);
 \draw[fill=white,thick] (1.9,0) circle (2.5pt);
 \draw[fill=black] (-.065,.55) rectangle (.065,.68);
 \node[below] at (-1.9,-.04) {$z_1$}; \node[below] at (1.9,-.04) {$z_2$};
 \node[right] at (.10,.62) {new tip};
 \node[below,align=center] at (-4.30,-.08) {surviving\\mark};
 \node[below,align=center] at (4.30,-.08) {surviving\\mark};
\end{tikzpicture}
\caption{One designated label with $r_i=3$. Each of its two marked outside components pays for
one port in $Q$. Adding the new tip restores the third occurrence.}\label{fig:ports}
\end{figure}

In an $m$-connected piece find a bounded junction $J$ at the cheaper of the two densities
\emph{before} deleting $Z=\bigcup_i Z_i$, where $z_0=|Z|\le m-a$. Pin $Z\cap J$ by trivial
paths. In the piece minus these pins, find a minimum system from the other terminals to $J\setminus Z$,
truncating at first entry. The piece minus the pins has the necessary connectivity and the target has
enough vertices. Temporarily delete the junction, terminals and paths.

In the localised graph choose a vertex-minimal induced $B$ of density at least the required $\mu$.
Apply Lemma~\ref{lem:linked} or Theorem~\ref{thm:knit} to $B$.
Every proper induced subset has density below $\mu$. Averaging the one-vertex deletions gives
$\dens(B)<\mu(|B|-1)/(|B|-2)\le\mu+1$, since $|B|\ge2\mu+1$. Consequently the induced junction has degeneracy at
most $2\mu+2$.

Write $F$ for the union of the junction and its minimum access linkage. Order first the last
pre-junction vertex on each nontrivial path (at most $z_0$ vertices), then $J$ in a degeneracy
order, then the remaining starts. Order the remaining internal path vertices by the hereditary
density bound $(3z_0-1)/2$ from Section~\ref{sec:separate}. A vertex before the last pre-junction
vertex can have neighbours in $J$ only among the at most $z_0$ pins and used targets, since any other
target shortens the system. The final groups therefore have at most $6z_0$ earlier neighbours,
counting the last vertices, used targets and starts as well as the internal degeneracy. Vertices
of $J$ have at most $2\mu+2+z_0$ predecessors adjacent to them. For the selected covers $t\ge3$. Put
$\mu(t)=\min\{5.1441(t-1),4.0701t\}$ in units of $n$. The additional constants from integer ports and rounded
loads are absorbed in $.03n$. As $6t\le2\mu(t)+t$, the degeneracy of $F$ is at most
\begin{equation}\label{eq:piececap}
 [2\mu(t)+t+.03]n .
\end{equation}

A bounded core is still needed before applying \eqref{eq:cap} to arbitrarily long access paths.
Take $X$ to consist of $J$, the path ends and the high-incidence exceptions \emph{on} these paths.
The remaining $Y=F\setminus X$ has hereditary density at most $2.01P+2$. At an exterior vertex
the number of neighbours in $Y$ is at most $3.015P$ outside the exceptions of Lemma~\ref{lem:path},
and at most $3z_0$ everywhere by shortcutting. Form the union $Q$ of all subsets of $Y$ with
minimum relative degree at least $5.28P$ into themselves together with $X$. Then
\[
 e(Q,X)\ge(5.28P-4.02P-4)|Q|\ge1.25P|Q|.
\]
By \eqref{eq:inc}, $V_0=X\cup Q$ has bounded order, and $Y'=Y\setminus Q$ peels below $5.28P$
counting $V_0$ as well. The very large junction multiplier makes it important to use the actual incidence
surplus of a piece. After adding the two boundary layers, the relative core of a piece uses $f_{.24}$ since
$5.28P-4.02P-4>1.24P$. On the history the smaller surplus gives $f_{.02}$. If $c_J,c_D$ denote the junction and
district multipliers in Theorem~\ref{thm:local}, put
\[
 H(u)=91[10^8u\,c_Du^3+8\cdot10^8u+7+(3\cdot10^8u+1)3\cdot10^{16}u].
\]
The two boundary layers together with $A$ have order less than $10^{28}u^2P$ by \eqref{eq:inc} and $k\le12P$.
Both order tests, after division by $P$, are
\begin{equation}\label{eq:fit}
\begin{aligned}
 (1+f_{.24})[c_Ju^3+12(3\cdot10^{16}u+4)+10^{28}u^2]&< e^{2u/5},\\
 (11\cdot10^{10}u)[H(u)+10^{28}u^2]&< e^{2u/5}.
\end{aligned}
\end{equation}
They hold for each pair of multipliers at its left endpoint, and $e^{2u/5}/u^j$ increases for $j\le5$. Including
contracted star centres in the bounded set is covered by the same allowance. For the auxiliary district, intake
$16.06P+2$ gives retained density above $6.49P$ at retention $.809$. The remainder of Lemma~\ref{lem:district}
uses only this density and the order test for the sample. Its union bound is still valid since $c_D<10^{91}$ and
$10^{101}u^5<e^u$ at $606$.

Apply \eqref{eq:cap} or Theorem~\ref{thm:ranges} to $V_0\subseteq F$. In ordinary colouring,
a common palette serves $V_0$ and $Y'$ in reverse peeling order. In lists or painting the exceptional
suffix consists of the off-path exceptions together with vertices having at least $P$ neighbours in
$V_0$. The former have order at most $3\cdot10^{16}uz_0$ and the latter at most $\binom{|V_0|}{2}$.
Put $V_0$ and the neighbours in $Y'$ of those suffix vertices on the same heads. There are at most
$3z_0$ such neighbours per exceptional vertex. Off the exceptional suffix the conflict loss is below
$4.015P$, and on it all heads can be suppressed. The head estimates of Lemma~\ref{lem:delete}
apply with these polynomially many tests. If $vP$ colours $V_0$, the resulting deletion costs at most
$(\max(v,5.28)+.002)P$. Restricting the degeneracy calculation to vertices of $F$ is essential:
the high-incidence exceptions outside the paths are tested only in the suffix.

Inside the remainder extract a connected host $C$ for a child call with $a$ labels as specified below.
To add its $a$ free starts, apply Lemma~\ref{lem:augment} to the \emph{whole piece minus the pins}. The
old starts are $Z\setminus J$, the target is $J\setminus Z$ and the saved paths miss $C$. The
connectivity is at least $z_0-|Z\cap J|+a$. Assign the new starts arbitrarily to the designated groups.
Together with the pins the junction now receives $z_0+a\le m$ terminals. Group $i$ sends
$|Z_i|+\mathbf1_{\{i\in A\}}\le r_i$. Knit the groups there. A rooted $K_a$ model in $C$
at the new tips extends along the augmented paths, which meet $C$ only at their starts.
Its branches give the designated adjacencies and carry the replacement marks.

\subsection{Unequal loads and the rooted induction}

Assign parent labels to lines of a projective plane of order $d$, with a piece at each point. Each pair of lines
meets. A uniform assignment gives $q=d^2+d+1$ pieces of relative load $\lambda=(d+1)/q$, and each label occurs
$d+1$ times. Over a prime-power field the points and lines are the one- and two-dimensional subspaces of its
three-dimensional vector space. At order one use a triangle. Rounding the line counts changes each point load by
$O(d+1)$.

To split a heavy point $O$, put $n_O=\floor{xn}$ labels on the $d+1$ lines through $O$ and
the rest on the other $d^2$ lines, distributing each set as evenly as possible. Divide the labels
at $O$ into three classes of sizes differing by at most one. Replace $O$ by three pieces, one
for each pair of classes. Labels that met at $O$ still meet. A label on a line through $O$ now
occurs in two pieces there and one at each of the other $d$ points of its line. Consequently
\[
 r_i=\begin{cases}d+2+\varepsilon,&\text{line through }O,\\
                   d+1+\varepsilon,&\text{other line},\end{cases}
 \qquad m=(d+1+\varepsilon)n+n_O .
\]
The three new pieces have limiting relative load $\lambda_1=2x/3$. At an ordinary point one
line through $O$ meets $d$ other lines, giving $\lambda_2=x/(d+1)+(1-x)/d$. Thus
$q=d^2+d+3$ and the nominal unrooted mean is $t_0=d+1+x$. For $(d,x)=(3,7/20)$
the two loads are $7/30$ and $73/240$, with $q=15$ and $t_0=87/20$. The largest
group has five ports unrooted and six rooted. For $(2,3/5)$ the corresponding maxima are
four and five. In both designs $|m-(t_0+\varepsilon)n|<1$, and rounding line loads and
thirds changes any piece size by fewer than $10^3$ vertices.

\paragraph{Accounting in units of $n$.}
Let $p\in[1,2]$ bound $P/n$, put $k=t_0+\varepsilon$, and write $T$ for the input divided by
$n$. In the uniform designs used here $d\le5$, so the maximum arity, including a root, is
at most seven in every case. At every nonbase call $n>e^{606}$, hence $m\ge10^9$ and
$\max_i r_i\le m/10^6$ as required by Theorem~\ref{thm:knit}. The direct price depends on
$m$, the paired price on $m-n+1$. Both are therefore covered by $\mu(k)n$ from
\eqref{eq:piececap} and its existing integer allowance. Pad the integer connectivity to
cover all marks. Each feasibility comparison has slack $.015n$, and the actual connectivity is
at most $12P$. Write $E_z(k,p,T)$ for the least eligible bare extraction price on the selected
template leaf.

For ordinary colouring a column $(A,c)$ of Theorem~\ref{thm:extract} applies at $T>Ak+.015$ and costs
$k/2+3p/4+ck+.001$. For lists and painting Proposition~\ref{prop:prefix} gives $2.5k$ at $T>4k+.015$. At
$T>(\sigma+2)k+.015$ it also gives
\[
 2k+\frac1{128}\sum_{i=1}^{128}
 \min\{y_i,\sigma Q_z(y_i,p)/(\sigma-1)\}+.001,\qquad y_i=ik/128.
\]
These are right rectangle sums of a nondecreasing function; the arguments of $Q_z$ here are normalised. Use
$\sigma=4,6,8,10,12,16,20,24,32,48,64,96,128$, or the largest quarter-integer up to $(T-.015)/k-2$ when it is at
least four. Equality in the intake with this last choice still leaves the allowance for the integer threshold.
At an empty footprint also allow \eqref{eq:fused} with $x=S_z+.001$. The logarithmic cost of ordinary repair,
the $O(P^{.9})$ deviations and fixed ceilings are below $.001n$ at either cutoff. At fixed absolute degeneracy
the handoff prices in \eqref{eq:cap}, multiplied by $P$, increase with $P$; all other substitutions of $pn$ for
$P$ enlarge the corresponding absolute prices. At a probe use the upper price for connectivity $2pn$, with the
physical extraction performed at $2P$.

For the junction put $\mu(k)=\min(5.1441(k-1),4.0701k)$ and $I=2\mu(k)/\gamma+.015$, where $\gamma$ is the
applicable junction retention. A bare host of price above $I$ supplies a dense graph by critical minimum degree,
followed by localisation. A failing leaf at input $T$ can also supply one when
\[
 T>I+.04,\qquad T>3k+p\,\operatorname{cap}_{z'}((I+.01)/p)+.015 ,
\]
with $z'=L$ for ordinary colouring and $z'=z$ otherwise. Indeed if all subgraphs have density below $\mu_0$ with
$2\mu_0/n\le I+.01$, peel a free vertex whenever its degree among the remaining free vertices is below the
integer input minus its bans and prescribed neighbours. If $C$ remains, summing its degree bounds gives
\[
 (N_{\rm int}-2\mu_0)|C|\le \mu_0|S|+2(kn+O(1))^2 .
\]
Here $e(C)<\mu_0|C|$ and $e(C)+e(C,S)\le\mu_0(|C|+|S|)$. The positive input gap gives $|C|=O(n)<P^{7/5}$
(already $10^6n<P^{7/5}$). Its degeneracy is at most $2\mu_0$. Losing at most $3kn+O(1)$ offers to priorities
and bans, it is serviceable by the cap test, and the reverse peeling order extends service. This contradicts
template failure.

For the ordinary outer host take a contraction-critical minor. It suffices that $10T/113>k+.015$, by
Corollary~\ref{cor:critical}; the preliminary bound puts the cut above $10^9$. A second sufficient test is
$T-k>S_Cp+.015$ and $T>2(5.1441)k+1.02p+.015$. In fact at a minimum cut of order $s$ every component has
chromatic number at least $r-s$, by colouring its complement with $r-1$ names. Some component has density below
$5.1441s$, or two sides would knit the cut classes as in the corollary. If $r-1>2(5.1441)s+1.02P$, counting its
degrees gives more than $1.02P|C|$ edges to the cut. Equation~\eqref{eq:inc} gives $|C|\le f_{.02}s<P^{7/5}$ for
$s\le12P$, contrary to $r-s>S_CP$. A complete critical minor supplies the required clique immediately.

\paragraph{From intake to child.}
Write $x_C=\max(7.052,S_C)+3.017$ and $x_z=\max(13.085,S_z+.001)$ otherwise. Start at $N$. In a rooted ordinary
host use bare extraction $e_0=E_C(k,p,N)$ and charge the lesser of $e_0+x_Cp$ and the star reserve
\eqref{eq:delta} with quotient cost $x_Cp$. In an ordinary outer host use $e_0=0$ and charge $x_Cp$. For lists
and painting use $e_0=E_z(k,p,N)$ and charge the lesser of $e_0+x_zp$ and the joint reserve \eqref{eq:fused} at
$x_z$. The elementary one-rate option obtained by feeding every core vertex heads on its first $N-2.5k$ eligible
observations charges $1.032p+(x_z+.002)pN/(N-2.5k-.015)$ under the same feasibility tests. It is dominated by
the two-rate option on the selected rows. Test the host junction at $N-e_0$, or by the failing-leaf test above;
a bare ordinary outer host requires the density test on its bare intake.

Subtract the selected history charge to obtain $M$. Require $M-E_z(2p,p,M)>14.1p+.015$ ($17.06p+.015$ at the
auxiliary cutoff). This pays for the district and its $P$ tips. At ownership let $b=(q-1)/q+.0001$ in the main
computation and $b=(q-1)/q$ in the auxiliary computation. The exact loss satisfies $b_0\le(q-1)P/q+1$. When
$k\ge2p$ and $M>bp+8p+.015$, the transferred input is $V=M-bp-.005$ by Lemma~\ref{lem:unit}. The $.005n$
includes the extra integer in the Hall ceiling. Otherwise pay for the bare probe and erase its vertices with a
private budget, giving $V=M-E_z(2p,p,M)-(b+.001)p$. For ordinary colouring the main transfer costs less than
$1.852$ on the rooted row and $.929$ on the outer row.

Select a new $kn$-connected failing leaf on each piece at $V$. Test its junction at $V-E_z(k,p,V)$ or by the
failing-leaf test. The separate cost of its paths per $n$ is
\[
 L(0),\qquad
 L(h)=p\left(\max\left\{5.28,\operatorname{cap}_z
       \big((2\mu(k)+k+.03+h)/p\big)\right\}+.002\right).
\]
Adding the $h n$ possible centres first in the quotient order gives exactly this increment in the bounded-core
degeneracy. In ordinary colouring charge the lesser of $E_C(k,p,V)+L(0)$ and the star reserve with this $L(h)$.
In list and paint modes also allow the joint reserve with $x=\max(5.282,S_z+.001)$. Including $B$ and $E$ there
calls for the general small-order bound on the enlarged core. Use the cheaper complete construction; the net
input $G_*$ is $V$ minus its charge. Every selected leaf in these comparisons supplies its junction and its
deletion estimate on that same leaf.

\paragraph{Induction.}
Let $A_0=\ceil{e^{u_0}}$ and let $R[s]$ be a price for a child at upper rank $s=P/n$ rounded up to the grid
$1,9/8,\ldots,2$. Given intake $R[s]n+1000\min(n,A_0)$, choose the connected template host before its roots are
known. If it has a $K_{2n}$ minor, \cite[(3.1)]{Kaw} roots a $K_n$ model at every choice of $n$ vertices.
Otherwise its exclusion is at most $\min(P,2n)$; the top state requires no original exclusion. For $n\le A_0$,
the finite paint bound at $2A_0$ is below $100n$ under exclusion of $K_{2n}$. The buffer pays for this and all
priorities and bans ($3kn+O(1)$), contradicting a failing template. For smaller rooted sizes the bare
connectivity extraction is still available from the input dominated by $1000n$, including the elementary
list/paint prefix or Nguyen's ordinary template connectivity proof.

For a child of load $\lambda$ round its label count up to $a^+\ge\max(\lambda n,a_{\rm actual})$, within $O(q)$
of $\lambda n$. Use
\[
 s'=\min\{t\in\{1,9/8,\ldots,2\}:t\ge\min(2,s/\lambda)\},\qquad
 G_*>\max_{\lambda}\lambda R[s']+.015 .
\]
We may weaken a smaller exclusion to $a^+$. At the child choose its universal host before augmenting, extend its
actual roots by dummy vertices there, then discard dummy branches. This respects every parent port. All active
counts satisfy $a^+<n$. Thus even the comparison of $R[2]$ with itself is justified by strong induction on the
integer $n$. Higher intake decreases the fractions charged by the reserve formulae, so the $1000A_0$ passes to
each child. The $.015n$ margin covers the integer load shifts: $(170+1000)10^3<.001e^{606}$.

\begin{table}[htbp]\centering\small
\caption{Rooted inputs per label at upper endpoints of the excluded-order ratio.}
\begin{tabular}{@{}rrrr@{}}\toprule
$s$&Ordinary&List&Paint\\\midrule
$1$&51.292&55.377&76.645\\
$9/8$&53.507&57.992&82.842\\
$5/4$&55.840&59.930&88.371\\
$11/8$&58.147&61.871&91.530\\
$3/2$&60.427&63.815&96.452\\
$13/8$&62.679&65.762&101.570\\
$7/4$&64.776&68.205&106.120\\
$15/8$&66.392&71.482&110.646\\
$2$&68.007&74.527&115.151\\
\bottomrule\end{tabular}\end{table}
The ordinary rows use the pointed $(2,3/5)$ design through $13/8$ and plane three thereafter. Lists use
$(2,3/5)$ at $1$, plane three at the next seven states, and $(3,7/20)$ at $2$. Painting uses plane four at the
first two states and plane five thereafter.

\begin{table}[htbp]\centering\small
\caption{Sufficient inputs and directed resource bounds. $H$ is the total history debit; the final column includes the $.015$ allowance.}
\begin{tabular}{@{}llrrrrrr@{}}\toprule
Mode&Call&$N$&$H$ at most&$M$ at least&$V$ at least&$G_*$ at least&Demand at most\\\midrule
Ordinary&rooted&68.007&25.38237&42.62463&40.77328&24.67248&20.94024\\
Ordinary&outer&43.911&12.04961&31.86139&30.93322&21.54949&20.94024\\
List&rooted&74.527&28.96219&45.56481&43.69294&22.68366&22.68363\\
List&outer&48.618&14.39467&34.22333&33.29516&22.94657&22.94639\\
Paint&rooted&115.151&48.30461&66.84639&64.90571&22.30288&22.30230\\
Paint&outer&73.952&24.06198&49.89002&48.91718&24.68661&22.30230\\
\bottomrule\end{tabular}\end{table}

The tightest of the six displayed rows is the rooted list comparison. Before rounding the
columns for display, $G_*>22.68366561$ and the demand including $.015$ is below $22.68362917$.
Thus more than $.0000364n$ remains. The per-label capacity bound uses precisely the total $m$
already charged on this row. The tables compare each row with every child load. On the
auxiliary ordinary row take $d=3$ at $R=68.400$, $B=44.206$ and use the top rooted state at all child sizes.
Both net inputs exceed $68.400(4/13)+.015$. The bare probes clear the larger district intake. The smaller Hall
allowance in this calculation is justified by the exact ceiling above.

Set $H=h(G)+1$. If $H>e^{755}$, use the outer row with $P=n=H$. Each main outer row passes again at its
displayed input minus $.000004$. Its seed costs, per $h(G)$, at most
\[
 \frac{1000+1500e^{-735}}{e^{20}-e^{-735}}<.000003 .
\]
For $H\le e^{755}$ the finite paint bound $47.39h$ covers lists and painting. For ordinary colouring when
$H>e^{620}$ the auxiliary row gives $44.206$ plus a reserve of at most
\[
 \frac{1000+1500e^{-606}}{e^{14}-e^{-606}}<.000832 .
\]
Its seed satisfies $2\ceil{e^{606}}<e^{620}$; for $H\le e^{620}$ use the strict finite paint bound $44.21h$.
These comparisons prove Theorem~\ref{thm:main}.

\section{Limits of the constructions}

\paragraph{Rooting a clique minor.}
Fix an integer $t\ge2$ and $1\le\alpha<3/2$. There are arbitrarily large even $n$ and $tn$-connected,
$(t-1)n$-linked graphs with a $K_{\ceil{\alpha n}}$ minor and $n$ roots admitting no rooted $K_n$ minor. To see
this, choose $0<\delta<\min(1/2,3/2-\alpha)$. Use $n$ roots in pairs, $100(t+1)n$ fillers and a universal clique
of $\floor{(1-\delta)n}$ vertices. Among roots and fillers draw independent fair edges, force the edge in each
root pair, and between each two root pairs force one of the four cross edges uniformly and independently. The
root pairs together with the universal singletons give the stated minor. With probability tending to one every
pair has more than $tn+3(t-1)n$ common filler neighbours, by the binomial tail and a union bound. These
neighbours give connectivity and, greedily off the terminals, the linkage.

In a rooted model at least $\delta n$ branches avoid the universal clique. If the order is at most $Cn$, at
least half of these branches have size at most $K=\ceil{4C/\delta}$. Keep one from each represented root pair,
obtaining at least $\delta n/4-O(1)$ short branches. Fix their candidate vertex assignment before revealing
edges. Between two of these branches all background edges can fail and the forced edge can miss the chosen
roots, with probability at least $(3/4)2^{-K^2}$. These failures use independent edge coordinates and distinct
pairs of original root pairs. The model probability is at most $\exp(-c_{\delta,t}n^2)$, while the number of
assignments is at most $(n+1)^{Cn}$. This proves the claim. The interval $[3/2,2)$ remains open for this rooting
argument.

\paragraph{The price of a fixed nested service guarantee.}
At ranks $r_i$, a nondecreasing sequence of requested service speeds $g_i$ requires label mass $\sum_i
r_i(g_i-g_{i-1})$. A complete join of cliques of orders $r_i-r_{i+1}$ attains this requirement in one round,
since the selected set has size at most one. Scaling gives the same statement for rational normalised ranks.

There is a lower envelope for the ranks that the balanced construction \eqref{eq:stage} can certify. Index its
$q$ blocks by points. Each label group is an $h$-subset, any two groups meet, and balance gives a fractional
matching of weight $q/h$ saturating each point. An extreme optimum has at most $q$ positive entries, so some
edge of weight at least $1/h$ is counted $h$ times by its point constraints. Hence $q/h+(h-1)/h\le h$. Put
$\beta=qx$. Dropping slack, the coefficient of $\sqrt{x}$ in the next rank divided by $P$ is at least
\[
 \frac{h}{\sqrt{q\beta}}\left(2\beta e^{2\beta}
       +\max\left\{g_h\beta e^\beta,\,
       \frac{2}{1-(1-1/q)\beta/2+\beta^2/6}\right\}\right) .
\]
This uses the exponential upper bounds on survival and the even Bonferroni upper bound on the ownership
integral. For $\beta\le.09$ use $2/\sqrt\beta$, and for $\beta\ge.5$ use the cut and density terms. For
$h=2,3,4$ the expression on each intervening interval is smallest at $q=h^2-h+1$: the product of the share
denominator and $\sqrt q$ increases with $q$. For $h\ge5$ we have $g_h=2(4.0701)$ and $h/\sqrt q\ge1+1/(2q)$,
since $h^2-q\ge h-1$. This pays the $\beta/(2q)$ correction to the share denominator. Taking left endpoints in
the increasing numerators, right endpoints in the positive denominator terms and the eighth Taylor lower
polynomial for the exponentials proves a coefficient of at least $6.20$ in 64 rational subintervals. A plane of
order $512$ with $\beta=.2197$ gives an upper rank coefficient below $6.213720$, so $6.215$ is already above an
attainable value.

With $t=-\log x$, consider $r(t)=\min(2,ce^{-t/2})$. Any staircase above this curve has at least its service
mass against increasing $g$, by $2g(0)+\int r\,dg$. The mass times the duration $\int dt/g$ bounds the online
cost. Let $y\in(0,2)$ solve $\log(c/y)=2/y-1$ and set $t_*=2\log(c/y)$. On $[0,t_*]$, the cumulative mass
$2-r(t)$ is below $yt/2$ with equality at $t_*$ by tangency. Integration against nondecreasing $g$ therefore
costs at least uniform density $y/2$ there. On the tail the density is $r/2$. Cauchy--Schwarz gives the minimum
$(2+y)(2\log(c/y)+4)$, attained with constant speed on the head and speed proportional to $r^{-1/2}$ afterwards.
Truncating on fixed finite intervals and then extending them justifies the vanishing cleanup limit. At the
certified $c=6.20$ the minimum exceeds $22.54394849$; at the comparison value $6.215$ it lies between
$22.55650991$ and $22.55650992$. This is a restriction on the balanced rank formula and its fixed marginal
guarantees.

\paragraph{Joins and two-shore cuts.}
For a complete join $A+B$, let $a=\chf(A)$, $b=\chf(B)$ and $h=h(A+B)$, with $n_A\ge n_B>0$. Choose $n_B$
vertices in $A$ of total optimal dual weight at most $a n_B/n_A$ and pair them with $B$. The mixed edges form
mutually adjacent branches meeting every model in the rest of $A$. By \cite{RS}, $2h\ge2n_B+(1-n_B/n_A)a$. If
$n_A\ge20a/11$ this gives slack $2h-a-b\ge9b/20$. Otherwise join separate models and use $3h(A)\ge4a-n_A$ from
\cite{BKT} and $2h(B)\ge b$. The slack is at least $(5a-2n_A)/3\ge9a/20$. Thus always
\[
                    2h-a-b\ge(9/20)\min(a,b).
\]

Take two random shores of $32P$ vertices each, with independent fair internal edges, and join them by a fixed
matching of size $4P$. With probability tending to one every same-shore pair has at least $4P$ common neighbours
(failure at most $e^{-P/2}$ per pair). The graph then has connectivity exactly $4P$. In any proposed $K_P$ model
at least $P/2$ branches have size at most $128$, for even $P$. More than $P^2/10$ pairs of short branches lack a
fixed matching edge; each pair misses all random edges with probability at least $2^{-128^2}$, on disjoint edge
coordinates. A union over $(P+1)^{64P}$ assignments gives an upper bound tending to zero. Both events already
coexist at $P=2^{20000}$. Thus such minor-free leaves occur inside the order envelope. Deleting each vertex
independently with probability $\beta$ leaves only $((1-\beta)^2+o(1))4P$ crossing edges with high probability.
More generally one copy can hit either endpoint of each matching edge with respective probabilities $x,x$ and
never hit both, giving exact survival $(1-2x)^q$ across independent copies. This explains the two-endpoint cut
test.

\paragraph{Numerical certificate.}
The accompanying Python program evaluates every selected finite transition and the geometric tail, the finite
density windows, and the rooted and outer resource inequalities with directed rational arithmetic. It brackets
exponentials by Taylor bounds and outward squaring, logarithms by a range-reduced series, and square roots by
integer square roots. It records the witnesses in \texttt{verification\_results.json}. The graph constructions,
game strategies, probabilistic implications and inductions are analytic arguments in the paper.

\appendix
\begin{samepage}
\section{Two lemmas for knitting bounded groups of terminals}\label{app:junctions}
Fix integers $m\ge10^9$ and $2\le a\le m/10^6$. We first find a junction inside a small
dense graph, then use it to solve a prescribed partition in a graph of unrestricted order.

\begin{lemma}\label{lem:short-junction}
If $D\ge4m+8a$ is an integer, $H$ is nonempty, $|H|\le2D$ and $\delta(H)\ge D-a$, then
$H$ contains an $m$-terminal junction for arity $a$.
\end{lemma}
\end{samepage}
\begin{proof}
If a cut of size $b<m$ splits $H$, the smaller interior $U$ has order at most $D-b/2$ and
minimum degree at least $D-a-b$. Hence $2\delta(U)-|U|\ge D-2a-3b/2>2m$. In $U$ join consecutive terminals of
each part in any ordering. Every nonadjacent pair has more than $2m$ common neighbours, enough to avoid the
terminals and all earlier helpers.

We may assume $H$ is $m$-connected. Fix a partition of $m$ terminals with $g$ nonsingleton parts, and put
$j=m-g$. Among forests on at most $D-a$ vertices covering the terminals, each component containing terminals of
exactly one part, minimise first the component count and then the order. Let $L$ be the occupied set and
$R=H-L$. A singleton part occupies one vertex. For any $v\in R$ divide each tree it touches into connected cells
rooted at its neighbours there, by simultaneous breadth-first growth. If a part of size $s$ supplies more than
$s+1$ neighbours, retain its terminal-containing cells in the touched trees and join those cells through $v$. At
least two cells disappear, and the other untouched trees stay fixed. This improves the forest. Thus each
nonsingleton part supplies at most $s+1$ neighbours, and
\[
 \delta(R)\ge d_*=D-a-m-g\ge3j+7a+2g,\qquad
 3d_*-(2D-m)\ge2m-3g+5a>0.
\]
The remainder is nonempty by the minimum degree. If $|L|\ge D-a-7$, then $2\delta(R)-|R|\ge2j+5a-7$. If $R$ is
disconnected, its smallest component $R_0$ has order at most $D-m/2$, and $2\delta(R_0)-|R_0|\ge 2j+m/2+6a$.
In the first case put $R_0=R$ if $R$ is connected. In each case $R_0$ is $j$-linked by \cite[Theorem 4.1]{TW}: at order at least $4j$ the first degree
comparison suffices. At order $v$ between $3j$ and $4j$ the bound $\delta\ge3j$ gives $3\delta\ge v+5j$. Its
minimum degree exceeds $2j$. Otherwise $R$ is connected, every terminal has a neighbour there and its diameter
is at most five, since three disjoint closed neighbourhoods on a six-edge geodesic would exceed $|R|$. We could
join two unfinished trees of the same part using at most six vertices while staying within budget. Consequently
the forest is finished in this last case.

In a linked remainder transport the $m$ terminals disjointly into it, pinning those already inside. This uses
$m$-connectivity and $|R_0|\ge3j\ge m$. Lemma~\ref{lem:knit} uses at most $m-g-b+\ceil{b/2}\le j$ pairs, with
$b$ singleton parts. Reattach the transport paths. This realises every prescribed partition.
\end{proof}

Put $D=4m+8a$ and write $\rho(W)=e(G)-e(G-W)$. Call $(G,X)$ \emph{massed} if $|X|\le m$,
$\rho(V(G)\setminus X)>D|V(G)\setminus X|$, and every separation $(A,B)$ with
$X\subseteq A$ and $|A\cap B|<|X|$ satisfies $\rho(B\setminus A)\le D|B\setminus A|$.

\begin{lemma}\label{lem:massed-junction}
Every massed pair $(G,X)$ is knitted up to arity $a$.
\end{lemma}
\begin{proof}
Suppose a massed pair
has a failing partition. Minimise $|G|$, then $\rho(V-X)$, then maximise $e(G[X])$ among such pairs. All
cross-part edges may be assumed present on $X$: adding one cannot help a disjoint realisation of the failing
partition.

Call a separation rigid if $X\subseteq A$, $B-A\ne\varnothing$, and $(G[B],A\cap B)$ is knitted up to arity $a$.
A solution in $A$ with its separator filled to a clique lifts. In every branch touching the separator send its
terminals within the branch to their first contacts with it. Their paths avoid fill edges. Knit these ports on
the other side and pad all unused separator vertices as singletons. Each branch uses at most one port per
terminal. This argument also lifts solutions across successive filled sides.

There is no rigid separation of order below $|X|$. Otherwise minimise its root side $A$ by inclusion and form
the filled graph on $A$. Its first mass bound survives subtracting $\rho(B-A)$. If the second survives, the
smaller pair and lifting yield a solution. If it fails, choose a violating heavy side $B'$ minimal by inclusion
in the filled graph, with root side $A'$. Its pair at $A'\cap B'$ is massed: a smaller-order violation inside
$B'$ extends to the whole graph by adjoining the outside to its root side, with a strictly smaller heavy side.
The filled clique $A\cap B$ lies on one side of $(A',B')$. If it lies on the root side, the violation lifts
directly to $G$, since fill edges do not touch the heavy interior. Otherwise the heavy side is knitted at its
separator by order minimality. Lifting its solutions through $B$ produces a rigid separation with root side
$A'\subsetneq A$. A rigid separation of order exactly $|X|$ would also solve the partition if $X$ links to its
separator on the root side. If that linkage fails, a minimum smaller cut towards the separator has disjoint
paths from the new boundary into the old one on its far side, by Menger. These paths and rigidity give a
forbidden smaller rigid cut.

Contract an edge $uv$ with an end outside $X$, retaining a root name when present. If the second mass inequality
fails afterwards, choose a minimal violating heavy side. As above it is massed at its separator and hence is
knitted by order minimality. If the contracted vertex is strictly on the root side the original cut violated
mass. If it is in the heavy interior, expand it to lift the solution on the heavy side, giving a rigid
separation of $G$. If it is in the separator, expand that separator to include both ends. Its order is at most
$|X|$. The heavy interior still has excess mass. The expanded heavy side is proper, since otherwise its
separator would include $X$ and a nonroot endpoint. Every smaller violating cut inside extends to $G$ with order
below $|X|$, so its boundary pair is massed. Minimality again gives rigidity. Thus the second mass inequality
survives contraction.

The first bound must fail after contraction since a solution would lift. More than $D$ incident edges are lost.
Apart from the contracted edge and duplicate neighbours, at most $a-1$ edges can become internal to $X$, by the
cross-part edges of the failed partition. Each such $uv$ therefore has at least $D-a+1$ common neighbours.
Deleting $uv$ cannot create a violating small cut: a newly permissible separation putting its ends on opposite
shores contains all these common neighbours. Minimality of incident edge count now gives $\rho(V-X)\le
D|V-X|+1$. Isolated nonroots can be deleted. Each root has an outside neighbour, since otherwise placing that
root alone off the separator $X-\{x\}$ gives a heavy side of excess mass. The common-neighbour bound gives more
than two exterior incidences at each root. Summing degrees over $V-X$, there is a nonroot of degree less than
$2D$. Its closed neighbourhood has order at most $2D$ and minimum degree at least $D-a$, so contains the
junction of Lemma~\ref{lem:short-junction}. Route $X$ disjointly to it, or take a minimum cut of order below
$|X|$ separating $X$ from it. In the latter case disjoint paths from the cut to the junction within its side
make the cut rigid. This proves that all massed pairs are knitted.
\end{proof}

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, posed the colouring and density-localisation problems,
directed the proof strategy, and take responsibility for the content of the paper. AI assistants (Codex and
Antigravity) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}